\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Fixed and varying sets of denominators in norm equations},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newenvironment{restatedcor}[1]{\par\medskip\noindent\textbf{Corollary~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Fixed and varying sets of denominators in norm equations}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We determine how many primes can be inverted while
solubility of full-rank affine norm equations remains
undecidable over a fixed computable subring of the rationals.
For prime power degree \(n\) the largest upper density is
\(1-1/(n(n-1))\), and in degree six it is \(17/18\).
A ternary cubic and a quaternary quartic can work together
up to the sharp joint bound \(55/72\).
If a membership program for the inverted primes is also
an input, the thresholds are \(1-1/n^2\) in prime power
degree and \(26/27\) in degree six, with \(121/144\)
for a cubic and a quartic promised to have the same answer.
We count fixed embeddings and compare cycles on the
normal closure to bound the missing ray classes, then use
weighted products of conjugates to encode halting at the
endpoints.
\end{abstract}
\section*{AI Disclosure}
The author posed the question and supplied background manuscripts.
OpenAI Codex developed the argument, drafted the text and ran
finite arithmetic checks.
The proof awaits author review and has not been formally
verified or externally refereed.
\tableofcontents
\clearpage

\section{Introduction}

For a cubic field \(K\), an integral basis
\((1,\omega_2,\omega_3)\) and a prime \(b\), consider
\[
      N_{K/\Q}\big(t+b(X_1+\omega_2 X_2+\omega_3 X_3)\big)=1 .
\]
If a set \(S\) of rational primes can occur in denominators,
the question is whether the residue of \(t\) occurs among
norm-one elements integral outside \(S\). How large can
\(S\) be while this question remains undecidable?
The cubic answer is \(5/6\) of all primes. The denominator
six counts the ordered pairs of different embeddings
of \(K\).

\subsection{Background and the decision problem}

Poonen~\cite{Poonen03} used elliptic curves to obtain
undecidability of Hilbert's tenth problem over a subring
of \(\Q\) obtained by inverting a set of density one.
Miller~\cite[Lemma 2.4 and Theorem 4.1]{RM19} exploited
splitting conditions for conics and constructed prime
sets in every Turing degree whose jump reduces to the
associated Diophantine problem. Density one can therefore
be compatible with undecidability when the polynomial
is unrestricted. Here the shape of the polynomial is
essential. In a different direction, Sun and Xie
\cite[Theorem 1.1, (1.1)]{SX} give a representation
with three integer coordinates and one nonnegative
coordinate. Our arguments are independent of that
preprint. They change the ring and do not decide the
three- or four-variable problem over the integers.

Let \(S\) be a set of rational primes and put
\(R_S=\Z[1/p:p\in S]\). Write \(\bar\delta(S)\) for the
upper limit of the proportion of primes up to \(x\)
that belong to \(S\), and \(\delta(S)\) for the limit
when it exists.

\begin{definition}\label{def:norm47}
For \(n\ge2\) let \(\mathcal N_n(S)\) ask for solubility of
\begin{equation}\label{eq:norm47}
 N_{K/\Q}\left(a+\sum_{j=1}^n v_j X_j\right)=c,\qquad
                         X_j\in R_S .
\end{equation}
The data are a degree \(n\) number field \(K\), given by
an irreducible polynomial, a rational basis
\(v_1,\ldots,v_n\) of \(K\), an element \(a\in K\) and
\(c\in\Q\). Thus the affine map has full rank. Clearing
denominators in the norm gives one integer polynomial.
\end{definition}

We use the word density for relative natural density
among rational primes. A fixed computable set means that
its membership test may be used throughout. A decision
algorithm for one such set may contain finite data that
the proof does not extract from its membership program.
The distinction matters even though the number field
can be allowed to vary.

\subsection{Main theorems}

Pairs of embeddings govern the possible changes of the
ideal of an element while keeping its norm fixed. We
count prime ideals in their composita using Chebotarev
and ray class fields~\cite{TZ,MilneCFT}. An averaging
argument shows that a single finite list of exceptional
fields suffices.

\begin{restated}{th:high47}
For every fixed \(n\ge2\) and every fixed computable
set \(S\) with
\[
                   \bar\delta(S)>1-\frac1{n(n-1)},
\]
the problem \(\mathcal N_n(S)\) is decidable, including
when \(K\) varies with the input. The algorithm need
not be uniform in a program deciding \(S\).
\end{restated}

For the opposite direction, fix a computably enumerable
complete set \(\mathcal H\subseteq\mathbb N\). For instance
we can take the indices of programs that halt on their
own index. A residue modulo a prime will encode each
index. We preserve the excluded residues by a weighted
product of conjugates. Its weights come from a linear
functional on a finite field.

\begin{restated}{th:low47}
For each prime power \(n=p^r\ge2\) there exist a set \(S\)
of primes with membership decidable in deterministic
polynomial time on binary inputs, a computable increasing
sequence of primes \(b_e\notin S\), and a fixed
\(F\in\Z[b,X_1,\ldots,X_n]\) such that
\[
 \delta(S)=1-\frac1{n(n-1)},\qquad
 e\in\mathcal H\ \Longleftrightarrow\
        \exists\boldsymbol X\in R^n\quad F(b_e,\boldsymbol X)=0 .
\]
The equivalence holds simultaneously for every number
field \(A\) of degree prime to \(p\) and every ring
\(R_S\subseteq R\subseteq\mathcal O_A[S^{-1}]\).
The family has degree \(n\) in the unknowns and comes from
\eqref{eq:norm47} for a single field and target one.
At positive inputs the solutions in \(R_S\) are Zariski dense.
Each fibre at a prime input is smooth and geometrically
integral, and every morphism into it from the affine line
over \(\mathbb C\) is constant.
\end{restated}

\begin{restatedcor}{cor:joint47}
There is also one such \(S\) of density \(55/72\) and one
sequence \(b_e\) for both a ternary cubic and a quaternary
quartic, with all the other conclusions of
Theorem~\ref{th:low47} for their respective primes
\(3\) and \(2\). In particular both equivalences hold over
the same intermediate rings whenever \(\gcd([A:\Q],6)=1\).
\end{restatedcor}

Corollaries~\ref{cor:interval47} and~\ref{cor:spectrum47}
allow the denominator set to vary between two fixed
sets. They give every limit computable density from
zero to the stated bound, with the same equations and
the same input primes. The negative implications persist
up an infinite tower of extensions of degree five.

The cubic and quartic constructions each keep primes
whose Frobenius is nonidentity in a fixed Galois field.
For the joint construction the two fields are disjoint.
Of the \(6\cdot12=72\) pairs of group elements,
\(5\cdot11=55\) avoid both identities. The primes added
later have density zero. Is there a better choice with
overlapping splitting conditions, or even with varying
number fields? Write \({\rm Spl}(E)\) for the primes
splitting completely in \(E\).

\begin{restated}{th:both48}
The largest possible upper density of a computable \(S\)
such that \(\mathcal N_3(S)\) and \(\mathcal N_4(S)\)
are both undecidable is
\[
                              55/72 .
\]
Equality can be attained with polynomial-time membership
and one sequence of prime inputs for both families.
At equality there are unique Galois fields \(E,L\)
inside \(\overline{\Q}\) with respective groups \(S_3,A_4\)
such that
\[
       \bar\delta\big(S\cap({\rm Spl}(E)\cup{\rm Spl}(L))\big)=0 .
\]
If \(S\) has natural density \(55/72\), it differs by
a set of density zero from the set of primes splitting
completely in neither field.
\end{restated}

\subsection{When the set of primes is an input}

In the uniform problem the algorithm also receives a
program deciding membership in \(S\) on binary primes.
It must answer correctly for every total program meeting
the density promise. The following theorems separate this
requirement from the fixed-set question.

\begin{restated}{th:uniform48}
For every \(n\ge2\) the uniform problem is decidable
under the promise
\[
                        \bar\delta(S)>1-\frac1{n^2}.
\]
\end{restated}

For each prime power degree fix the base set \(S_*\)
of Section~\ref{sec:uniform48}. It is given by a
Frobenius condition with finitely many exceptions.

\begin{restated}{th:boundary48}
For every prime power \(n\ge2\) there is no uniform
decision algorithm under the promise
\(\delta(S)=1-1/n^2\). One fixed equation and a uniformly
polynomial-time family of membership tests suffice.
Every set used is \(S_*\) or its enlargement at primes
of a single binary length. Each ring separately admits
a decision procedure for the full class \(\mathcal N_n(S)\).
\end{restated}

The distinction already appears for a cubic. With a
fixed ring the maximum in Corollary~\ref{cor:sharp47}
is \(5/6\). To construct a family of rings for the uniform
problem we may include a third of the remaining sixth of
the primes, giving \(5/6+1/18=8/9\). A change at one
binary length can then provide the first solution of
one fixed equation. In degree six we use two blocks of
three letters in place of the six elements of a field.

\begin{restated}{th:six48}
Let \(m=p^r\) with \(p\) an odd prime and \(r\ge1\).
In degree \(n=2m\) there is a fixed computable \(S\)
of density \(1-1/(2m^2)\) for which \(\mathcal N_n(S)\)
is undecidable. For the uniform problem one fixed equation
suffices for undecidability at density
\[
                       1-\frac{1-1/p}{2m^2}.
\]
The membership tests in both constructions take polynomial
time. In particular the uniform threshold in degree six
is exactly \(26/27\).
\end{restated}

\begin{restated}{th:fixedsix48}
The maximum upper density of a computable \(S\) for which
\(\mathcal N_6(S)\) is undecidable is \(17/18\).
\end{restated}

For the last row of Figure~\ref{fig:degree47}, we also
consider a joint uniform problem. The input specifies
one ring by a membership program and gives two equations,
one of each degree. Under the promise that the answers
agree, the task is to determine this common answer.

\begin{restated}{th:promise48}
The common-answer problem in degrees three and four is
decidable when \(\bar\delta(S)>121/144\). At
\(\delta(S)=121/144\) it is undecidable, even for two
fixed equations and uniformly polynomial-time membership
programs. The sets used for this lower bound differ
from a fixed set only at primes of at most one binary
length per input.
\end{restated}

Figure~\ref{fig:degree47} summarizes these results.
In other degrees which are not prime powers we obtain
a stronger sufficient condition for uniform decidability
in Proposition~\ref{prop:extra48}.

\begin{figure}[htbp]
\centering
\begin{tabular}{@{}lccc@{}}
\toprule
Degree & Group in construction & Fixed \(S\) & Program for \(S\)\\
\midrule
Three & \(S_3\) & \(5/6\) & \(8/9\)\\
Four & \(A_4\) & \(11/12\) & \(15/16\)\\
Six & \(C_3\wr C_2\) & \(17/18\) & \(26/27\)\\
Joint & \(S_3\times A_4\), \(S_3\times_{C_2} D_4\) & \(55/72\) & \(121/144\)\\
\bottomrule
\end{tabular}
\caption{Maximum upper densities allowing undecidability.
The last row lists the groups for the two constructions
in column order. On a fixed ring both problems must
be undecidable. With a program for the ring we impose
the common-answer promise. Here \(D_4\) has order eight.}
\label{fig:degree47}
\end{figure}

For the fixed ring in the last row, even allowing arbitrarily many unknowns
in a single quadratic equation still gives a decidable
problem. We prove this comparison in
Section~\ref{sec:quadratics47}, using the approximation
theorems of Colliot-Th\'el\`ene and Xu~\cite{CTX}.
The number three is thus the least possible total degree
of an undecidable family on this ring. No minimality of
the number of unknowns is implied.

\section[Norm equations above the density threshold]{Norm equations above the density threshold}
\label{sec:high47}

The relevant number of embeddings will be \(n(n-1)\).
To change a fractional ideal without changing its absolute
norm we can transfer a valuation from one prime to another
above the same rational prime. The transfer comes from a
single prime in a field attached to an ordered pair of
distinct embeddings. Using these fields in place of the
entire normal closure also lets us vary \(K\).

\subsection{Changes of ideal at fixed norm}

For a number field \(E\) and \(m\ge1\), let \(C_m(E)\)
be its narrow ray class group modulo \(m\mathcal O_E\)
with every real place included. Ideals in the group are
prime to \(m\). We use effective arithmetic of number fields
and ray class groups~\cite{CohenStevenhagen,MilneCFT}.
In particular one can compute the groups, natural projections,
classes of ideals and maps induced by norms for these moduli.
For the last assertion, a principal generator congruent
to one locally modulo \(m\) has relative norm congruent
to one, by the local determinant formula. Total positivity
also passes to the norm. Class and unit group computations
can use unconditional bounds. We require no time bound
on these computations.

Let \(L\) be the normal closure of \(K\), \(G=\operatorname{Gal}(L/\Q)\)
and \(\Sigma\) the set of embeddings \(K\hookrightarrow L\).
Choose one ordered pair \((i,j)\) in each \(G\)-orbit
of pairs of distinct members of \(\Sigma\). Put
\[
 P_{ij}=i(K)j(K),\qquad
 \Delta_{ij}(\mathfrak A)=
 \frac{i^{-1}N_{P_{ij}/i(K)}\mathfrak A}
      {j^{-1}N_{P_{ij}/j(K)}\mathfrak A}.
\]
The degree \([P_{ij}:\Q]\) equals the length of the orbit
by the stabilizer formula. Each map \(\Delta_{ij}\)
induces a homomorphism \(C_m(P_{ij})\to C_m(K)\).

For \(P=P_{ij}\) let \(D_m(P)\subseteq C_m(P)\) be
generated by the prime ideals above primes of \(S\)
unramified in \(L\). We only use \(m\) supported outside
\(S\). Let \(H_m(K)\subseteq C_m(K)\) consist of the
classes of fractional ideals of absolute norm one
supported above \(S\). Denote the analogous subgroup from
just the primes ramified in \(L\) that belong to \(S\)
by \(H_m^{\rm ram}\). This latter group can be computed
by integer linear algebra at finitely many primes.

\begin{lemma}\label{lem:pairs47}
One has
\[
 H_m(K)=H_m^{\rm ram}\prod_{(i,j)}
                         \Delta_{ij}\big(D_m(P_{ij})\big).
\]
\end{lemma}
\begin{proof}
Each quotient has absolute norm one. Conversely, take
a rational prime \(p\in S\) unramified in \(L\).
Write \(f_1,\ldots,f_s\) for the residue degrees of
the primes of \(K\) above it. These primes correspond to
the cycles of a Frobenius element on \(\Sigma\).
Take embeddings from two distinct cycles \(a,b\).
The orbit of their ordered pair under Frobenius has
length \(\operatorname{lcm}(f_a,f_b)\). It corresponds
to a prime of the field for that pair, transported to
our chosen representative by conjugation. The two
relative residue degrees are \(f_b/g,f_a/g\), where
\(g=\gcd(f_a,f_b)\). The quotient of the norms therefore
has exponent vector
\[
                        (f_b e_a-f_a e_b)/g
\]
in the standard basis of \(\Z^s\). These primitive
differences generate the full kernel of the row of
residue degrees. Indeed divide that row by its common
gcd and call the resulting entries \(h_b\).
Take integers \(u_b\) with \(\sum_b u_bh_b=1\).
For a kernel vector \(x\),
\[
             x=\sum_{a,b}x_a u_b(h_b e_a-h_a e_b).
\]
Each summand is an integer multiple of one of the
differences or zero. The kernel is zero for \(s=1\).
Norm one imposes the kernel condition separately
at every rational prime, proving the lemma.
\end{proof}

\begin{example}\label{ex:transfer47}
For \(T^3-2\) at \(5\) the factors are
\(T-3\) and \(T^2+3T+4\), the latter with nonsquare
discriminant \(-7\bmod5\). A pair crossing the two cycles
has length two and gives the change \((2,-1)\).
For \(T^4-T^3-3T+4\) at \(31\) there are two cycles
of length two. The pair gives \((1,-1)\). Using
\((2,-2)\) alone would miss half of the kernel.
\end{example}

\begin{lemma}\label{lem:ray47}
For computable \(S\), solving~\eqref{eq:norm47} reduces
uniformly to computing \(H_m(K)\) at a modulus supported
outside \(S\).
\end{lemma}
\begin{proof}
If \(c=0\), invert the affine map at zero and test
the denominators. Otherwise scale the affine map by
a positive integer and the target by its \(n\)-th
power. In an integral basis this gives a coset
\(t+D R_S^n\) with \(D\) an integral matrix of
nonzero determinant and target \(c'\in\Z\setminus\{0\}\).
Write \(m\) for the part of \(|\det D|\) supported
outside \(S\). The adjugate identity shows that the
coset contains the translate by \(mR_S^n\) of any
of its points. Thus we require an element \(y\) of
\(\mathcal O_K[S^{-1}]\) with norm \(c'\) and one of a
computable set of residues modulo \(m\mathcal O_K\).

Choose signs at the real embeddings with product the
sign of \(c'\), using the empty product if necessary.
At each \(p\mid c'\) allocate \(\nu_p(c')\) to the
primes above \(p\), with weights their residue degrees.
Outside \(S\) enumerate the finitely many nonnegative
allocations. In \(S\) choose any one integral allocation,
allowing negative entries, using the gcd test.
Reject if a necessary allocation does not exist.
This gives finitely many fractional ideals \(J\) of
absolute norm \(|c'|\). All possible ideals of \(y\)
are among the products of such a \(J\) with ideals
of norm one supported above \(S\).

For each \(J\), refine the allowed residues at \(p\mid m\)
to precision \(p^{\nu_p(m)+\nu_p(c')+1}\), keeping
only residues with the valuations of \(J\) at the
primes above \(p\). These are determined at that
precision because each valuation is at most \(\nu_p(c')\).
Choose an integral nonzero representative \(z\) of each
refined residue with the chosen real signs. A translate
of a full lattice in the archimedean space meets the
specified open cone, so enumeration suffices.
Now test
\[
                         [J/(z)]\in H_m(K).
\]
A solution in the refined class has \(y/z\) totally
positive and congruent to one locally modulo \(m\),
giving this test. Conversely if it passes, multiply \(J\)
by an allowed ideal of norm one so that the ratio to
\((z)\) has a totally positive generator \(\gamma\)
congruent to one modulo \(m\). Then \(z\gamma\) has the
desired signed norm and the original permitted residues.
This proves the reduction.
\end{proof}

\subsection{Why only finitely many fields need extra information}

Put \(d=n(n-1)\), and let \(\epsilon=1-\bar\delta(S)\).
Choose a sequence \(x\to\infty\) along which the fraction
of primes outside \(S\) tends to \(\epsilon\).
For fixed \(P=P_{ij}\), let \(X_P(p)\) be the number of
degree-one primes of \(P\) over \(p\), ignoring ramification
in \(L\). This is the number of fixed points of Frobenius
on the orbit of \((i,j)\). In particular \(X_P\le d\).

\begin{lemma}\label{lem:index47}
If \(d\epsilon<1\), the groups \(D_m(P)\) for this
fixed field can be computed using a single finite table
depending on \(P,S\).
\end{lemma}
\begin{proof}
The prime ideal theorem in ray classes
\cite{MilneCFT,TZ} gives relative mass
\(1/[C_m(P):D_m(P)]\) to prime ideals whose class is in
\(D_m(P)\), with the count up to norm \(x\) divided by
\(\pi(x)\), the number of rational primes up to \(x\).
Those of residue degree greater than one contribute
\(O_P(\sqrt x)\) before division. The degree-one primes
have total mass one and the rational primes outside \(S\)
can remove at most \(d\epsilon\) of this mass along the
chosen sequence. Hence
\[
                   [C_m(P):D_m(P)]\le(1-d\epsilon)^{-1}.
\]
Take a modulus \(m_0\) attaining the maximum index.
For \(m\mid M\), both supported outside \(S\), the
projection \(C_M(P)\to C_m(P)\) is onto and carries
\(D_M(P)\) onto \(D_m(P)\), since the generating primes
are the same. For \(M=\operatorname{lcm}(m,m_0)\)
the group \(D_M(P)\) is thus the full preimage of
\(D_{m_0}(P)\), by equality of indices. Its projection
computes \(D_m(P)\). The table consists of \(m_0\) and
the subgroup at this modulus.
\end{proof}

\begin{lemma}\label{lem:exceptions47}
If \(d\epsilon<1\), only finitely many isomorphism classes
of degree \(n\) fields \(K\) have \(D_m(P)\ne C_m(P)\)
for even one pair field and one allowed modulus.
\end{lemma}
\begin{proof}
Suppose there were infinitely many. Choose one such pair
field \(P_i\) and modulus per field, with distinct normal
closures \(L_i\) of the original fields inside
\(\overline{\Q}\). This is possible since each finite
Galois extension has finitely many subfields. The failure
at the chosen modulus gives, along our sequence,
\begin{equation}\label{eq:miss47}
 \liminf_{x\to\infty}
 \frac1{\pi(x)}\sum_{\substack{p\le x\\p\notin S}}
                   X_{P_i}(p)\ \ge\ \tfrac12 .
\end{equation}
Indeed at least half of the classes lie outside the
proper subgroup, and all their degree-one primes away
from ramification lie over primes outside \(S\).

Pass to a subsequence with \(L_i\cap L_j=B\) for distinct
\(i,j\), with \(B\) Galois over \(\Q\). To see this,
choose a Galois field of maximal degree contained in
infinitely many \(L_i\). Degrees are bounded by \(n!\).
Keep fields containing it and discard any equal to it.
After selecting one field, only finitely many others
intersect it in a larger field, by maximality and
finiteness of its subfield lattice. Continue inductively.

For any fixed \(r\) use uniform measure on the Galois
group of \(L_1\cdots L_r\) over \(\Q\). Write \(X_i\)
for the fixed point count on the corresponding orbit.
Conditioned on the restriction to \(B\), the \(X_i\) are
pairwise independent. Indeed each pair projects onto the
fibre product of the two Galois groups over that of \(B\)
by the intersection property. Full independence of all
\(r\) variables is unnecessary.

Each conditional mean \(\mu_i\) is at most \(d/2\).
In fact \(N_i=\operatorname{Gal}(L_i/B)\) is a nontrivial
normal subgroup. It fixes no embedding pointwise as a
group, since otherwise transitivity and normality would
make it fix all embeddings, contradicting faithfulness.
Each \(N_i\)-orbit of ordered pairs therefore has at least
two members. On a coset of \(N_i\) the mean fixed point
count is the number of \(N_i\)-orbits stabilized by the
coset. On a stabilized orbit of size \(s\), each point
is fixed with probability \(1/s\), which proves the
formula. Thus
\[
 \mathbb E\left(\frac1r\sum_{i=1}^r(X_i-\mu_i)\right)^2
                     \le d^2/r .
\]
The squared expression is a class function. By
Chebotarev~\cite{TZ} it has the same limiting mean on
rational primes, with the finitely many ramified primes
discarded. Use Cauchy--Schwarz for the centered part of
the average in~\eqref{eq:miss47} and bound the rest by
\(d/2\) times the proportion omitted. We obtain
\[
                   \tfrac12\le d\epsilon/2+d/\sqrt r .
\]
Here the limit in \(x\) is taken first for each fixed
\(r\). Letting \(r\) tend to infinity contradicts
\(d\epsilon<1\).
\end{proof}

\begin{theorem}\label{th:high47}
For every fixed \(n\ge2\) and every fixed computable
set \(S\) with
\[
                   \bar\delta(S)>1-\frac1{n(n-1)},
\]
the problem \(\mathcal N_n(S)\) is decidable, including
when \(K\) varies with the input. The algorithm need
not be uniform in a program deciding \(S\).
\end{theorem}
\begin{proof}
Use the finite list of exceptional fields of
Lemma~\ref{lem:exceptions47}, with the tables of
Lemma~\ref{lem:index47} for their pair fields. Field
isomorphism and transport of the data are effective
by factoring a defining polynomial. For all other
fields take the full ray groups. Lemmas~\ref{lem:pairs47}
and~\ref{lem:ray47} complete the algorithm. The proof
does not compute the exceptional list or the maximizing
moduli from an index for \(S\).
\end{proof}

\begin{example}\label{ex:density47}
For a cubic field the largest possible pair orbit
has size six. At upper density \(9/10\), the bound
on the index is \(5/2\), hence at most two.
For quartics at upper density \(19/20\), the same
calculation gives \(1/(1-12/20)=5/2\).
At \(5/6\) and \(11/12\), respectively, this argument
gives no bound. We next construct examples at exactly
those two densities.
\end{example}

\section[Undecidability at equality]{Undecidability at equality}
\label{sec:low47}

Fix a computably enumerable complete set \(\mathcal H\)
of nonnegative integers. We encode it by primes \(b_e\)
that are never inverted. A norm-one element in a prescribed
class modulo \(b_e\) will certify membership.

We treat the individual and joint constructions together. Work either with one
prime power degree \(n=p^r\), or with both \(3,4\). Subscripts indicating
the degree are usually suppressed. The primes \(p\) in
the joint construction are distinct.

\subsection{A linear functional on the embeddings}

By the solvable inverse Galois theorem~\cite{SW47} there
is a Galois extension \(L/\Q\) with group
\[
        G=\{x\mapsto ax+b:a\in\mathbb F_n^\times,\
                                   b\in\mathbb F_n\}.
\]
Indeed the translations form an abelian normal subgroup
with cyclic quotient. Let \(K\) be the fixed field of the
stabilizer of zero. Its embeddings \(\iota_i\) into \(L\)
are indexed by \(i\in\mathbb F_n\), with \(\iota_0\)
the inclusion, and \(G\) acts sharply doubly transitively.
One can fix this finite data once and for all, or find
it by enumerating number fields and computing their
normal closures and permutation groups.

\begin{example}\label{ex:fields47}
For \(3\) take \(T^3-2\), irreducible by Eisenstein's
criterion with discriminant \(-108\), giving \(S_3\).
For \(4\) take \(f=T^4-T^3-3T+4\), with discriminant
\(4225=65^2\). Modulo \(2\) there is exactly one root,
and modulo \(31\) there are none. The Galois group lies
in \(A_4\) and contains a three-cycle and a double
transposition. The latter moves the fixed point of the
former, so the group is transitive. Its order is divisible
by both four and three, giving \(A_4\). This is the affine
group on \(\mathbb F_4\), with the three nonzero translations
acting as the double transpositions. The two normal closures
are linearly disjoint since \(S_3\) and \(A_4\) have no
common nontrivial quotient.
\end{example}

Let \(M=L\) or the compositum of the two normal closures.
Its Galois group is the indicated group or their product.
Start \(S\) with all rational primes unramified in \(M\)
whose Frobenius is nonidentity in \emph{each} factor.
Call this set \(S_0\). Chebotarev gives the stated
density for one degree and \((5/6)(11/12)=55/72\)
for both. Later additions will split completely in \(M\).

Choose a nonzero \(\mathbb F_p\)-linear functional
\(\ell:\mathbb F_n\to\mathbb F_p\). With \(c_i\) the
least nonnegative representative of \(\ell(i)\), put
\[
                 W(u)=\prod_i\iota_i(u)^{c_i}
                            \quad(u\in K^\times).
\]

\begin{lemma}\label{lem:weight47}
If \(N_{K/\Q}u=1\) and \(\mathfrak q\) lies over a prime
in \(S_0\), then \(p\mid v_{\mathfrak q}(W(u))\).
\end{lemma}
\begin{proof}
The vector \(v_i=v_{\mathfrak q}(\iota_i(u))\) has sum
zero and is constant on cycles of the affine Frobenius
at \(\mathfrak q\). For \(a\ne1\) the sum of the labels
in each cycle is its length times the fixed point
\(t=b/(1-a)\), by a geometric sum after translating by
\(t\). Thus \(\sum_i v_i i=0\) in \(\mathbb F_n\).
For a nonzero translation the cycles all have length
\(p\) and their label sums are all \(\sum_{k=0}^{p-1}kb\).
The sum of one valuation per cycle is zero in \(\Z\),
so the same conclusion holds, including in characteristic
two. Applying \(\ell\) proves the divisibility.
\end{proof}

\begin{example}\label{ex:weight47}
For the cubic a transposition gives a permutation of
\((2k,-k,-k)\). All three entries agree modulo three.
For the quartic a double transposition gives a permutation
of \((k,k,-k,-k)\) and a three-cycle gives one of
\((-3k,k,k,k)\). All entries agree modulo two.
A vector \((1,-1,0,0)\) at a split prime need not have
this property.
\end{example}

\subsubsection*{A residue that cannot yet occur}

Choose a large rational prime \(q_0\), different from
the primes \(p\), splitting completely in \(M\),
with a principal prime \(\mathfrak q_0=(\gamma_0)\)
above it. The prime ideal theorem in the principal narrow
class supplies infinitely many degree-one choices.
Choose \(\sigma\in\operatorname{Gal}(M/\Q)\) so that in
each factor \(\sigma^{-1}\) moves the label \(0\) to a
label of nonzero weight. Define, separately for each \(K\),
\[
                  v=N_{M/K}(\gamma_0/\sigma\gamma_0).
\]
Then \(N_{K/\Q}v=1\), \(q_0v\in\mathcal O_K\), and
\[
                  p\nmid v_{\mathfrak q_0}(W(v)).
\]
In fact, writing \(H=\operatorname{Gal}(M/K)\), the
valuation of \(\tau N_{M/K}(\gamma_0)\) at \(\mathfrak q_0\)
is one for \(\tau\in H\) and zero otherwise. With
\(\sigma\gamma_0\) it is one exactly on \(\sigma^{-1}H\).
This gives the two nonzero entries \(1,-1\) of the
embedding vector. All its conjugate vectors have entries
in \(\{0,1,-1\}\).

For a finite set \(T\) of previously added split primes,
disjoint from \(q_0\), set
\[
 U_{T,p}=\{z\in M^\times:p\mid v_{\mathfrak q}(z)
             \text{ for every }\mathfrak q\text{ outside }T\}
                    /M^{\times p}.
\]
The condition on places refers to the rational prime
under a finite place. This is a finite effective group.
In the ring of \(T\)-integers, write \((z)=\mathfrak a^p\).
The map to \([\mathfrak a]\) has image the \(p\)-torsion
of the class group and kernel the group of \(T\)-units
modulo \(p\)-th powers. Class and unit computations give
representatives, using principal generators of the
\(p\)-th powers of the chosen ideals.

\begin{lemma}\label{lem:marker47}
Fix a generator \(g\) of \(\mathbb F_{q_0}^\times\).
For each \(T\) there are arbitrarily large primes \(b\)
splitting completely in \(M\), with \(b\equiv g\bmod q_0\),
such that for every chosen degree the following hold.
\begin{enumerate}
\item The representatives of \(U_{T,p}\) are units at
\(b\) and reduce to \(p\)-th powers at every prime over \(b\).
\item The element \(W(v)\) is a unit at \(b\) and fails
to be a \(p\)-th power at some prime over \(b\).
\end{enumerate}
Such primes can be found by search.
\end{lemma}
\begin{proof}
Adjoin to \(M\) the \(p\)-th roots of unity and the
\(p\)-th roots of all representatives and their conjugates,
for all chosen degrees. The resulting Galois field \(E\)
is unramified at \(q_0\). Indeed the valuations there
are multiples of \(p\), and after dividing out local
\(p\)-th powers we take roots of units in residue
characteristic different from \(p\). These roots lie in
unramified extensions by Hensel's lemma.

Enlarge \(E\) to a Galois field by adjoining a primitive
\(q_0\)-th root of unity and the \(p\)-th roots of
\(W(v)\) and its conjugates for each degree. At a place
over \(\mathfrak q_0\) the inertia group fixes \(E\)
and maps onto \(\mathbb F_{q_0}^\times\) on the cyclotomic
extension by total ramification. For each degree it
also acts through a surjection onto \(\mu_p\) on the
chosen root of \(W(v)\). Indeed the valuation prime to
\(p\) forces ramification index \(p\) over the local
field of \(E\).

Choose an inertia element inducing \(g\) on the cyclotomic
extension and acting nontrivially on each chosen radical.
To see that this can be done, on the fibre above \(g\)
each radical character either takes all values or factors
through the cyclotomic quotient and hence takes a generator
as its sole value. On the kernel the nontrivial projections
can be prescribed together, since their orders are distinct
primes. Chebotarev gives arbitrarily large rational primes
with this arithmetic Frobenius at a suitable place, avoiding all
supports of the representatives. They split in \(E\).
Reduction of the radicals at that place gives both
assertions, since the residue field downstairs is
\(\mathbb F_b\) and contains \(\mu_p\). The conditions
are finite residue tests.
\end{proof}

\subsection{Adding primes without losing the earlier tests}

Call \(b_e\) the marker for \(e\). At stage \(s\) take
\(T\) to be all split primes added so far. Introduce
\(b_s\) by Lemma~\ref{lem:marker47}, larger than \(q_0\),
all primes in \(T\) and all earlier markers. Run the
enumeration of \(\mathcal H\) for \(s\) steps and serve
each index \(e\le s\) seen by then and not yet served,
in increasing order. Once served, an index is never
served again.

To serve \(e\), add a nonempty finite set of new rational
primes \(q\), splitting completely in \(M\), each having
a prime ideal generated by a totally positive integral
\(\gamma\) with
\begin{equation}\label{eq:serve47}
 \gamma\equiv\gamma_0\pmod{b_e\mathcal O_M},\qquad
 \gamma\equiv1\pmod{b_i\mathcal O_M}
                        \quad(0\le i\le s,\ i\ne e).
\end{equation}
The following implementation specifies the set of primes
added. Its time bound concerns membership in \(S\) alone.

\begin{lemma}\label{lem:clock47}
The additions can be made so that \(\delta(S\setminus S_0)=0\)
and \(S\) is decidable in deterministic polynomial time.
\end{lemma}
\begin{proof}
Put \(m=\prod_{i=0}^s b_i\). Choose a totally positive
integral lift \(z\) of \eqref{eq:serve47} by the Chinese
remainder theorem and addition of large multiples of \(m\).
In the narrow ray class field \(D\) of \(M\) modulo \(m\)
and all real places take the arithmetic Artin element
\(\tau\) of \((z)\). This extension is Galois over \(\Q\),
since the modulus is invariant. Compute the field and
element by class field algorithms~\cite{CohenStevenhagen,MilneCFT}.
For instance, once the field is given one can factor
\((z)\) and compute Frobenius on residue fields to
determine its Artin element.

There are infinitely many rational primes with Frobenius
conjugate to \(\tau\). Each such unramified prime splits
in \(M\), since \(\tau\) fixes \(M\). At a place with
Frobenius \(\tau\), the prime below in \(M\) has class
\([(z)]\) and hence a generator as in~\eqref{eq:serve47}.
We exclude all earlier primes added, \(q_0\), the current
markers and finitely many bad primes specified below.

Here is a test polynomial in the size of its written data
and the bit length of a candidate \(q\). Write \(D=\Q(\theta)\)
with \(\theta\) integral, minimal polynomial \(f\), and
\(\tau\theta=h(\theta)\) for \(h\in\Q[T]\). Store dense
coefficients and exclude primes dividing the discriminant of
\(f\) or the denominators of \(h\). For prime \(q\) test
\[
              \deg\gcd(f,T^q-h)>0\quad\text{over }\mathbb F_q.
\]
A common root specifies a reduction of \(\theta\) at a
prime above \(q\). Its Frobenius and \(\tau\) have the
same value there on \(\theta\), hence coincide since
the conjugates have distinct reductions. The converse is
immediate. Use modular powering and polynomial gcd, with
deterministic primality testing~\cite{AKS}. Membership in
the fixed set \(S_0\) is also polynomial time by the same
test with fixed fields and finitely many exceptions.

Run this construction as a deterministic machine with a
clock counting elementary steps from the beginning of the
entire construction. Write the complete test data before
opening an interval. At the step \(a\) of opening, all data
have length at most \(a\), using a sequential tape model.
Search in increasing order for a passing prime of bit
length greater than \(a\). Close the interval at step \(c\)
after finding it and writing all its bits, so that its
length is at most \(c\). Add \emph{all} passing primes
with lengths in \((a,c]\). Enumerate this finite set before
proceeding. Each search terminates by Chebotarev, so every
marker is eventually computed and every required service
takes place. The endpoints may be read from the transition
history, with an opening flag set just after step \(a\) and
the same flag cleared just after step \(c\). A clock can
be kept by an extra tape advancing one square each step,
marking each endpoint when reached.

For a \(k\)-bit input simulate the first \(k-1\) steps.
If an interval is then open, it is the unique interval
containing \(k\), whether or not it is about to close.
Use its already written data to test the input. Otherwise
no addition has length \(k\). This simulation and test
are polynomial in \(k\). No time bound on a whole stage
or the map \(e\mapsto b_e\) is needed.

For fixed \(j\) all but finitely many added primes are
\(1\bmod\prod_{i\le j} b_i\). Indeed all but finitely many
services take place after those markers and concern other
indices, so take the absolute norm in~\eqref{eq:serve47}
using the positive generator. The relative density of this
progression tends to zero with \(j\), proving the claim.
\end{proof}

\subsubsection*{The equation and both directions}

Choose an integer \(a\) with \(ag\equiv1\bmod q_0\).
Fix an integral basis \(\omega_1,\ldots,\omega_n\) of
\(\mathcal O_K\). The polynomial is
\begin{equation}\label{eq:poly47}
 F(b,\boldsymbol X)=q_0^n\left[
 N_{K/\Q}\left((1-ab)v+
                     b\sum_{j=1}^n\omega_jX_j\right)-1\right].
\end{equation}
It has integer coefficients since \(q_0v\) is integral.
At \(b=b_e\) the shift \((1-ab)v\) itself is integral
and reduces to \(v\) modulo \(b\). The factor \(1-ab\)
removes a denominator at \(q_0\) without any restriction
on the prime divisors of \(b-1\).

\begin{theorem}\label{th:low47}
For each prime power \(n=p^r\ge2\) there exist a set \(S\)
of primes with membership decidable in deterministic
polynomial time on binary inputs, a computable increasing
sequence of primes \(b_e\notin S\), and a fixed
\(F\in\Z[b,X_1,\ldots,X_n]\) such that
\[
 \delta(S)=1-\frac1{n(n-1)},\qquad
 e\in\mathcal H\ \Longleftrightarrow\
        \exists\boldsymbol X\in R^n\quad F(b_e,\boldsymbol X)=0 .
\]
The equivalence holds simultaneously for every number
field \(A\) of degree prime to \(p\) and every ring
\(R_S\subseteq R\subseteq\mathcal O_A[S^{-1}]\).
The family has degree \(n\) in the unknowns and comes from
\eqref{eq:norm47} for a single field and target one.
At positive inputs the solutions in \(R_S\) are Zariski dense.
Each fibre at a prime input is smooth and geometrically
integral, and every morphism into it from the affine line
over \(\mathbb C\) is constant.
\end{theorem}

\begin{corollary}\label{cor:joint47}
There is also one such \(S\) of density \(55/72\) and one
sequence \(b_e\) for both a ternary cubic and a quaternary
quartic, with all the other conclusions of
Theorem~\ref{th:low47} for their respective primes
\(3\) and \(2\). In particular both equivalences hold over
the same intermediate rings whenever \(\gcd([A:\Q],6)=1\).
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{th:low47} and Corollary~\ref{cor:joint47}]
For \(e\in\mathcal H\) use any prime added in its service.
Then
\[
                 u=N_{M/K}(\gamma/\sigma\gamma)
\]
has norm one, is integral outside this prime and reduces
to \(v\) modulo \(b=b_e\). The integral basis writes
\((u-(1-ab)v)/b\) with coefficients in \(R_S\), as required.

For \(e\notin\mathcal H\) let \(T\) be the finite set used
at its introduction. Suppose first that an element \(y\)
of \(\mathcal O_K[S^{-1}]\) has norm one and satisfies
\[
                 y\equiv v^d\bmod b,\qquad p\nmid d.
\]
At every prime outside \(S\) it is a unit, by the norm.
Lemma~\ref{lem:weight47} implies that all valuations of
\(W(y)\) are multiples of \(p\) outside \(T\) and the later
additions. For a later added prime, \eqref{eq:serve47}
provides a generator congruent to one modulo \(b\),
since \(e\) is never served. The conjugate generators,
also one modulo \(b\), cover every prime of \(M\) above it.
Divide \(W(y)\) by powers of these generators to cancel
all such valuations. Only finitely many are nonzero.
The result represents a class of \(U_{T,p}\) and still
reduces to \(W(v)^d\) modulo \(b\). It and the chosen
representative are units at \(b\), so the intervening
\(p\)-th power is a power of a unit there. This contradicts
both residue conditions of Lemma~\ref{lem:marker47}.

Now suppose a solution over \(\mathcal O_A[S^{-1}]\)
exists. The expression inside the norm in~\eqref{eq:poly47}
defines \(w\) in \(K\otimes_\Q A\) with norm one over
\(A\). Take \(y=N_{K\otimes A/K}(w)\), the determinant
on a free module of rank \(d=[A:\Q]\). Its coordinates
are integral outside \(S\) by using an integral basis of
\(A\), and \(y\equiv v^d\bmod b\) by reducing the matrix.
Taking the determinant over \(\Q\) in the two orders gives
\(N_{K/\Q}y=1\). This contradicts the preceding paragraph
and needs no linear disjointness assumption on \(A\).
The two extreme rings settle all intermediate rings.

For prime \(b\) the affine map in~\eqref{eq:poly47}
is invertible over \(\Q\), and over \(M\) the equation
becomes \(\prod_i Z_i=1\). This is a smooth torus of
dimension \(n-1\). Its coordinate functions on any
affine line must be polynomial units and thus constant.
In particular no polynomial change of variables can
remove an unknown, since a nonempty cylinder contains
an affine line.

Finally, at a served index the powers \(u^{1+j(b-1)}\)
for \(j\ge0\) have the required residue, since \(b\)
splits completely. At the prime \((\gamma)\) the vector
of valuations of \(\iota_i(u)\) is a difference of two
coordinate vectors, exactly as for \(v\). At its conjugates
these differences run through all ordered pairs by double
transitivity. If a character \(\prod Z_i^{r_i}\) takes
a root of unity value at \(u\), all these differences
give valuation zero, forcing the \(r_i\) to be equal.
That character is trivial on the torus. Distinct characters
therefore take distinct values at \(u^{b-1}\). A finite
linear combination vanishing on our progression has all
coefficients zero by the Vandermonde determinant. This
proves Zariski density.
\end{proof}

\begin{example}\label{ex:both47}
For the joint construction take an extension of degree
five. In the quotient by cubes the residue class is
squared because \(5\equiv2\bmod3\). In the quotient by
squares it is unchanged. Thus both persist. In degree six
both exponents reduce to zero and the argument proves
neither negative implication.
\end{example}

\begin{corollary}\label{cor:sharp47}
For prime power \(n\) the largest possible upper density
of a computable \(S\) for which \(\mathcal N_n(S)\) is
undecidable is \(1-1/(n(n-1))\). At this maximum a fixed
prime-input family is computably enumerable complete.
\end{corollary}
\begin{proof}
Combine Theorems~\ref{th:high47} and~\ref{th:low47}.
The affirmative instances over \(R_S\) are computably
enumerable by searching tuples. The reduction uses only
the computable map to prime inputs.
\end{proof}

There is no claim that every set at the boundary yields
undecidability. Nor does this result apply to arbitrary
degree \(n\) polynomials above the threshold. The proof
of decidability uses all the coordinates of a field norm,
while the negative examples use an infinite choice of
allowed denominators.

\subsection{Varying the ring while keeping the equation}

There is considerable freedom between the primes needed
to construct a point and the primes that can be allowed
without introducing one. This also gives a statement about
infinite algebraic extensions.

\begin{corollary}\label{cor:interval47}
For either construction put \(P=S\setminus S_0\).
Then \(P\) has density zero and polynomial-time membership.
Let \(B/\Q\) be any algebraic extension in which every
finite subextension has degree prime to \(p\). Write
\(\mathcal O_B\) for its algebraic integers. With the same
polynomial and input sequence,
\[
  e\in\mathcal H\ \Longleftrightarrow\
    \exists\boldsymbol X\in R^n\quad F(b_e,\boldsymbol X)=0
    \qquad\big(R_P\subseteq R\subseteq\mathcal O_B[S^{-1}]\big).
\]
No computability assumption on the intermediate ring is
required. The decision problem here takes only the integer
coefficients as input.
\end{corollary}
\begin{proof}
The statement about \(P\) follows from Lemma~\ref{lem:clock47}.
The point at a served index uses only the prime \(q\in P\)
of that service. In particular division by \(b_e\) in the
proof introduces no denominator there, since the numerator
is zero modulo \(b_e\). The same holds for the entire dense
progression. In the reverse direction the finitely many
coordinates of a point belong to some finite subextension
\(A\) of \(B\). Clearing their permitted denominators gives
elements of \(A\) integral over \(\Z\), so the determinant
argument applies in \(\mathcal O_A[S^{-1}]\).
\end{proof}

\begin{example}\label{ex:tower47}
Take the positive real roots and put
\(B=\bigcup_{m\ge0}\Q(2^{1/5^m})\). Each step contains
the preceding field and the degree over \(\Q\) at level
\(m\) is \(5^m\) by Eisenstein at two. Every finite
subextension lies at a finite level and therefore has
degree prime to six. Both reductions hold throughout the
same interval of rings, for example over
\(R_P[2^{1/5^m}:m\ge0]\). The lower endpoint still requires
infinitely many inverted primes.
\end{example}

Call a real number limit computable if it is the limit
of a computable sequence of rationals, with no prescribed
rate of convergence.

\begin{corollary}\label{cor:spectrum47}
In prime power degree the natural densities of computable
sets \(T\) for which \(\mathcal N_n(T)\) is undecidable
are exactly the limit computable numbers in
\([0,1-1/(n(n-1))]\). All are attained with deterministic
polynomial-time membership and with the same fixed family
and input sequence for this degree. For every limit
computable density in \([0,55/72]\) the joint construction
likewise works with one fixed pair of families and one
sequence.
\end{corollary}
\begin{proof}
Necessity for a single degree follows from
Theorem~\ref{th:high47} and the computable proportions
of primes up to successive integer bounds. Let
\(D=\delta(S_0)\) and let \(\alpha\in[0,D]\) be a
desired limit computable density. It remains to choose
a subset of \(S_0\) of density \(\alpha\), keeping the
whole of \(P\).

Choose an odd prime \(l\) unramified in \(M\). For
\(q\ne l\) prime, write its ordinary base \(l\) digits
as \(q=\sum_{j\ge0}a_jl^j\), and set
\[
                      z(q)=\sum_{j\ge1} a_j l^{-j}.
\]
For every fixed \(h\ge1\), prescribing the first \(h\)
fractional digits, using terminating expansions, selects
\(l-1\) reduced classes modulo \(l^{h+1}\). The field
\(\Q(\zeta_{l^{h+1}})\) is totally ramified at \(l\),
so its intersection with \(M\) is trivial. Chebotarev
in the compositum gives density \(D/l^h\) for each
such prescription together with membership in \(S_0\).
Consequently \(q\in S_0,\ z(q)<t\) has density \(Dt\)
for every fixed \(0\le t\le1\), by bracketing between
adjacent multiples of \(l^{-h}\).

Run a machine successively printing rational approximations
to \(\alpha/D\) clipped to \([0,1]\). On a \(k\)-bit
input simulate \(k\) steps, using the last fully written
value \(t_k\) or zero if none is complete. Retain a
prime of \(S_0\) other than \(l\) exactly when
\(z(q)<t_k\). This needs only polynomial time, since
both rational descriptions have length \(O(k)\).
The thresholds tend to \(\alpha/D\). Bracketing them
eventually between any fixed upper and lower bounds
within \([0,1]\), with the endpoint inequalities allowed,
gives density \(\alpha\). Adjoin \(P\) and apply
Corollary~\ref{cor:interval47}.
\end{proof}

\begin{example}\label{ex:seven47}
For the joint ring take \(\alpha=3/4\). The threshold
for the digits is \((3/4)/(55/72)=54/55\). For instance
\(l=7\) is unramified by Example~\ref{ex:fields47}.
The first two fractional digits put the threshold between
\(48/49\) and \(49/49\), since
\(48\cdot55=2640<2646=54\cdot49\).
Increasing the number of digits gives the exact density
without changing either equation.
\end{example}

\section[The joint cubic and quartic threshold]{The joint cubic and quartic threshold}
\label{sec:joint48}

Corollary~\ref{cor:joint47} uses two disjoint splitting
fields, so that the densities of the two nonsplitting
conditions multiply. One might try to increase the
joint density by arranging an intersection. A second
possibility is that each field separately admits a
decision procedure but no single procedure works over
the entire degree. We address both issues.

\subsection{Counting outside a prescribed splitting field}

Keep the ray groups \(D_m(P)\) of
Section~\ref{sec:high47}. We call a degree \(n\) field
exceptional if one of these groups for its ordered pairs
is proper at some allowed modulus. Different moduli or
pairs for one field do not count as different exceptions.
Write \({\rm Spl}(E)\) for the unramified primes splitting
completely in a finite Galois field \(E/\Q\).

\begin{lemma}\label{lem:positive48}
Fix \(K\) and one of its pair fields \(P\). If the
primes in \(S\) admitting at least one degree-one prime
in \(P\) have positive upper density, all \(D_m(P)\)
are computable from a single finite table for this pair.
\end{lemma}
\begin{proof}
Along a subsequence the indicated primes have proportion
at least some \(c>0\), after deleting the finitely many
primes ramified in the normal closure of \(K\). Every
such prime contributes at least one prime ideal to the
count in \(D_m(P)\), for every allowed \(m\). Hence
\([C_m(P):D_m(P)]\le 1/c\) by the prime ideal theorem
in ray classes. The maximizing modulus and projection
argument of Lemma~\ref{lem:index47} applies unchanged.
\end{proof}

For an unramified prime \(q\) write \(X_P(q)\) for the
number of degree-one primes of \(P\) over \(q\). Sums
of these counts are normalized by \(\pi(x)\). For a
set \(U\) of rational primes define
\[
       M_x(P,U)=\frac1{\pi(x)}
                        \sum_{\substack{q\le x\\q\in U}}X_P(q).
\]
All occurrences of ramified primes in this notation may
be omitted. We take the limit for each finite list of
fields before increasing the length of the list.

\begin{lemma}\label{lem:outside48}
Suppose \(D_m(P)\ne C_m(P)\), and \(E/\Q\) is finite
Galois. With \(r=[E:E\cap P]\) one has
\[
 \liminf_{x\to\infty}
 M_x\big(P,\{q:q\notin S,\ q\notin{\rm Spl}(E)\}\big)
                      \ \ge\ \tfrac12(1-1/r).
\]
\end{lemma}
\begin{proof}
Take the subfield \(D\) of the ray class field of \(P\)
fixed by \(D_m(P)\). The extension \(D/P\) is abelian
of degree \(h\ge2\). In the Galois extension \(DPE/P\)
a uniform element acts nontrivially on \(D\) with
probability \(1-1/h\). Conditional on acting trivially
on \(PE\), it is uniform on
\(\operatorname{Gal}(D/(D\cap PE))\) upon restriction
to \(D\). Its probability of acting nontrivially on
\(D\) can only decrease. The conditioning event has
probability \(1/r\). Consequently the probability of
acting nontrivially on both fields is at least
\((1-1/h)(1-1/r)\).

By Chebotarev over \(P\) this probability is the density
of the corresponding prime ideals, with the same
normalization as \(M_x\), since ideals of higher residue
degree contribute zero limiting mass. At a prime ideal
of degree one, trivial Frobenius on \(PE\) means complete
splitting of the rational prime in \(E\). Nontrivial
Frobenius on \(D\) places its class outside \(D_m(P)\),
hence the rational prime is outside \(S\), apart from
the fixed finite exceptions. This proves the bound.
\end{proof}

\begin{lemma}\label{lem:mean48}
Suppose infinitely many distinct normal closures \(L_i\)
of degree \(n\) fields occur, with one pair field \(P_i\)
chosen per closure. Pass to a subsequence with
\(L_i\cap L_j=B\) for \(i\ne j\) as in
Lemma~\ref{lem:exceptions47}. Suppose that for each \(i\)
the group \(\operatorname{Gal}(L_i/B)\) has at most \(c\)
orbits on the chosen pair orbit. If \(U\) is a set of
primes with \(\liminf_x M_x(P_i,U)\ge a\) for each \(i\),
then
\[
                         a\le c\,\underline\delta(U),
\]
where \(\underline\delta\) denotes lower relative density.
\end{lemma}
\begin{proof}
For the first \(s\) fields subtract from each fixed point
count its conditional mean given the restriction to \(B\).
This mean is at most \(c\) by the coset calculation of
Lemma~\ref{lem:exceptions47}. The centered average has
second moment at most \(n^2(n-1)^2/s\) by pairwise
conditional independence. This is a calculation on the
compositum and transfers to the primes by Chebotarev.
Along a sequence realizing the lower density of \(U\),
Cauchy--Schwarz gives \(a\le c\,\underline\delta(U)
+n(n-1)/\sqrt s\). Let \(s\) tend to infinity. No
independence assumption on \(U\) enters this argument.
\end{proof}

\subsection{What simultaneous failure requires}

\begin{proposition}\label{prop:cubic48}
If \(\bar\delta(S)\ge55/72\) and \(\mathcal N_3(S)\)
is undecidable for computable \(S\), then there is an
\(S_3\)-extension \(E/\Q\) with
\(\bar\delta(S\cap{\rm Spl}(E))=0\).
\end{proposition}
\begin{proof}
Only finitely many cubic fields up to isomorphism are
exceptional. Otherwise take one proper group per field
with distinct closures and common intersection as above.
The transitive cubic groups are \(C_3,S_3\). In either
case the pair stabilizer is trivial, and every nontrivial
normal subgroup has order at least three. Thus there
are at most two orbits for the subgroup in
Lemma~\ref{lem:mean48}. A proper ray subgroup misses
at least half the degree-one mass, giving
\[
                1/2\le 2(1-\bar\delta(S))
                    \le 34/72<1/2 ,
\]
a contradiction. If each of the finitely many exceptions
had positive upper density of split primes in \(S\),
Lemma~\ref{lem:positive48} and the proof of
Theorem~\ref{th:high47} would give decidability. A cyclic
cubic closure has split density \(1/3>17/72\), so it
cannot be the required exception.
\end{proof}

\begin{lemma}\label{lem:quartic48}
Suppose \(E/\Q\) is an \(S_3\)-extension,
\(\bar\delta(S\cap{\rm Spl}(E))=0\) and
\(\bar\delta(S)\ge55/72\). Only finitely many quartic
fields up to isomorphism are exceptional.
\end{lemma}
\begin{proof}
Let \(U=\{q:q\notin S,\ q\notin{\rm Spl}(E)\}\).
Since \({\rm Spl}(E)\) has density \(1/6\),
\(\underline\delta(U)=5/6-\bar\delta(S)\le5/72\).
Suppose infinitely many exceptions occur and choose a
subsequence of one permutation group type with distinct
normal closures and pairwise intersection \(B\). The
transitive subgroups of \(S_4\) have orders \(4,8,12,24\),
by orbit-stabilizer and Lagrange. Those of order four are
regular, those of order eight are Sylow two-subgroups,
and the unique index-two subgroup is \(A_4\).

For the groups of order four or eight a pair orbit has
size at most eight. A nontrivial normal subgroup fixes
no point as a group, so \(c\le4\). Also \([E\cap P:\Q]\)
divides both six and a power of two, giving \(r\ge3\).
Lemmas~\ref{lem:outside48} and~\ref{lem:mean48} would give
\[
                      1/3\le4\cdot5/72<1/3 .
\]

For \(A_4\) and \(S_4\), every nontrivial normal subgroup
contains the four-group of double transpositions and the
identity. Indeed conjugates of a double transposition
generate that group, a four-cycle squares to a double
transposition, and normal closures of three-cycles and
transpositions contain the four-group. The four-group
acts freely on letters and hence on ordered pairs, so
\(c\le3\). No pair field can contain \(E\). In the
\(A_4\) case there is no \(S_3\) quotient. In the \(S_4\)
case such a quotient has kernel the normal four-group,
whereas the pair stabilizer contains a transposition.
It follows that \(r\ge2\), giving the contradiction
\[
                      1/4\le3\cdot5/72<1/4 .
\]
\end{proof}

\begin{theorem}\label{th:both48}
The largest possible upper density of a computable \(S\)
such that \(\mathcal N_3(S)\) and \(\mathcal N_4(S)\)
are both undecidable is
\[
                              55/72 .
\]
Equality can be attained with polynomial-time membership
and one sequence of prime inputs for both families.
At equality there are unique Galois fields \(E,L\)
inside \(\overline{\Q}\) with respective groups \(S_3,A_4\)
such that
\[
       \bar\delta\big(S\cap({\rm Spl}(E)\cup{\rm Spl}(L))\big)=0 .
\]
If \(S\) has natural density \(55/72\), it differs by
a set of density zero from the set of primes splitting
completely in neither field.
\end{theorem}
\begin{proof}
Attainment follows from Corollary~\ref{cor:joint47}.
Assume both problems are undecidable and the upper
density is at least \(55/72\). Take \(E\) from
Proposition~\ref{prop:cubic48}. By Lemmas~\ref{lem:quartic48}
and~\ref{lem:positive48}, some quartic pair field \(P\)
must have upper density zero in \(S\) for the primes
admitting a degree-one prime there. Otherwise the
finitely many additional tables would suffice for all
quartic fields. Let \(L\) be its normal closure, which
is the closure of the original quartic since \(P\)
contains an embedded copy of that field.

For a group of order four or eight the degree-one set
contains \({\rm Spl}(L)\). The intersection \(L\cap E\)
has degree at most two, so the mass of \({\rm Spl}(L)\)
outside \({\rm Spl}(E)\) is at least
\((1-2/6)/8=1/12>5/72\). For \(S_4\) the degree-one
set consists of the primes whose Frobenius fixes at least
two letters. Identity and the six transpositions have
density \(7/24\). Even removing all of \({\rm Spl}(E)\)
leaves at least \(1/8>5/72\). Both cases contradict
\(\underline\delta(U)\le5/72\) for the set \(U\) in
Lemma~\ref{lem:quartic48}.

Only \(A_4\) remains. Here the pair action is regular,
so we must miss \({\rm Spl}(L)\) up to upper density zero.
The fields \(L,E\) are linearly disjoint. The union of
the two splitting sets has density
\[
                   \frac16+\frac1{12}-\frac1{72}
                             =\frac{17}{72}.
\]
This forces equality and gives the symmetric difference
assertion when the natural density exists.

Two distinct \(S_3\)-extensions intersect in degree at
most two. Their splitting sets have union of density
at least \(2/6-2/36=5/18>17/72\). This proves uniqueness
of \(E\). Two distinct \(A_4\)-extensions have intersection
of degree at most three, by the normal subgroups of
\(A_4\). A second such field would add at least
\(1/12-1/72-3/144>0\) to the excluded mass, by subtracting
its possible intersections with the first two splitting
sets. This proves uniqueness of \(L\).
\end{proof}

\begin{example}\label{ex:joint48}
At upper density \(4/5\), which is smaller than both
individual thresholds, the two decision problems cannot
both be undecidable. Indeed the cubic obstruction would
leave \(5/6-4/5=1/30\) of the primes available to omit
outside \({\rm Spl}(E)\), while the cheapest quartic
obstruction there costs \(5/72>1/30\). On the boundary
itself, the set of primes splitting completely in neither
of the two fields of Example~\ref{ex:fields47} has density
\(55/72\). Without the later additions it has a decision
procedure for both problems, as we show next.
\end{example}

\subsection{Why the additions of density zero matter}

\begin{proposition}\label{prop:frob48}
There is a single algorithm for affine norm equations
of full rank, even with variable degree, if \(S\) is
given by a union of Frobenius classes in a specified
finite Galois extension \(E/\Q\), with a specified finite
set of exceptions. Membership at ramified primes is
part of the data. This includes finite \(S\), in
particular \(S=\varnothing\).
\end{proposition}
\begin{proof}
Use Lemma~\ref{lem:ray47}. Write \(D/K\) for the narrow
ray class field at the required modulus. Choose a finite
Galois field \(V/\Q\) containing \(E,D\), and put
\(\Gamma=\operatorname{Gal}(V/\Q)\),
\(H=\operatorname{Gal}(V/K)\). All these data and the
Artin isomorphism are computable by the field arithmetic
used above. Handle the finitely many primes ramified in
\(V\), dividing the modulus or listed as exceptions
separately. For each inverted prime in that list take
a basis of the integral kernel of the row of residue
degrees and include the corresponding ideal classes.

For every \(\sigma\in\Gamma\) with allowed restriction
to \(E\), take the cycles of its left action on
\(\Gamma/H\), with representatives \(g_iH\) and lengths
\(f_i\). Let \(a_i\in C_m(K)\) correspond to
\[
                    (g_i^{-1}\sigma^{f_i}g_i)|_D
\]
under the arithmetic Artin isomorphism. Include
\(\prod_i a_i^{z_i}\) for a basis of the integral kernel
of the row \((f_i)_i\). Indeed, if \(\mathfrak Q\)
has Frobenius \(\sigma\), the corresponding primes of
\(K\) are \((g_i^{-1}\mathfrak Q)\cap K\). Their residue
degrees and classes are exactly the \(f_i,a_i\), since
the relative Frobenius raises residues to the \(q^{f_i}\)-th
power for the underlying rational prime \(q\). The
choice of representative has no effect in the abelian
quotient over \(K\). Every listed \(\sigma\) occurs
outside the finite exceptions by Chebotarev. Thus we
have precisely a generating set of \(H_m(K)\), proving
the assertion.
\end{proof}

In particular the restriction to full-rank norms prevents
the construction from proving undecidability over the
ordinary integers. At equality in Theorem~\ref{th:both48}
we can start from a ring with both problems decidable and
add just the primes of the density-zero set in
Corollary~\ref{cor:interval47} to make both undecidable.

\section[When the prime set is part of the input]{When the prime set is part of the input}
\label{sec:uniform48}

Supplying a program deciding membership in \(S\) still
leaves a difficulty. A search can enumerate generators
of \(H_m(K)\), but how can one tell that the last required
generator has appeared? We show that at sufficiently high
density all the possible generators are present. At the
boundary even a change confined to primes of one binary
length can encode an arbitrary halting question.

\begin{definition}\label{def:uniform48}
For fixed \(n\), the uniform problem takes the data of
Definition~\ref{def:norm47} and a program for the
characteristic function of a set \(S\) of rational primes.
Under a density promise it asks whether the equation has
a solution over \(R_S\). The algorithm need only be correct
for total programs meeting the promise.
\end{definition}

\subsection{A count of disagreements}

Let \(H_m^{\rm all}(K)\) denote the subgroup of \(C_m(K)\)
obtained by using all primes unramified in the normal
closure of \(K\) and prime to \(m\), together with just
the ramified primes in \(S\). Lemma~\ref{lem:pairs47}
and the prime ideal theorem give
\[
 H_m^{\rm all}(K)=H_m^{\rm ram}
            \prod_{(i,j)}\Delta_{ij}(C_m(P_{ij})).
\]
This group is uniformly computable. Throughout, \(m\)
is supported outside \(S\).

\begin{lemma}\label{lem:disagree48}
If \(H_m(K)\) is proper in \(H_m^{\rm all}(K)\), then
a union of Frobenius classes of relative prime density
at least \(1/n^2\) is omitted by \(S\) up to a finite set.
\end{lemma}
\begin{proof}
Choose a character of \(H_m^{\rm all}(K)/H_m(K)\)
of prime order \(l\). Extend its pullback to a character
\(\chi:C_m(K)\to\mathbb C^\times\), possible by adjoining
generators one at a time and taking roots. The extension
need not have order \(l\), but its values on the indicated
subgroup are \(l\)-th roots of unity.

Let \(D/K\) be the narrow ray class field and \(V/\Q\)
its normal closure. Put \(\Gamma=\operatorname{Gal}(V/\Q)\)
and \(H=\operatorname{Gal}(V/K)\). View \(\chi\) by
arithmetic reciprocity as a character of \(H\). Index
the embeddings of \(K\) by cosets \(i=g_iH\). For
\(\sigma\in\Gamma\) fixing \(i\) put
\[
                     u_i(\sigma)=\chi(g_i^{-1}\sigma g_i).
\]
The value is independent of the representative. For a
pair of distinct embeddings the quotient \(u_i/u_j\)
on their common stabilizer corresponds under reciprocity
over \(P_{ij}\) to \(\chi\circ\Delta_{ij}\). Indeed the
stabilizer fixes the pair field, and restricting Artin
elements to the two conjugate ray class fields amounts
to taking the respective ideal norms. Equivalently one
can check this on unramified prime ideals of the pair
field by the relative residue degree formula and then
use Chebotarev over that field. Thus each quotient
character has order one or \(l\). At least one is
nontrivial, since \(\chi\) kills \(H_m^{\rm ram}\) and
is nontrivial on \(H_m^{\rm all}(K)\).

For uniform \(\sigma\in\Gamma\), let \(Y(\sigma)\) count
ordered pairs of distinct fixed embeddings with
\(u_i(\sigma)\ne u_j(\sigma)\). Each pair orbit on
which the quotient character is nontrivial contributes
exactly \(1-1/l\) to the mean. Indeed the probability
of fixing a specified pair is the reciprocal of its
orbit size, and conditional on fixing it the character
is uniform on the \(l\)-th roots of unity. In particular
\(\mathbb EY\ge1-1/l\).

If \(\sigma\) fixes \(s>0\) embeddings, their values
are all in one coset of \(\mu_l\). Let their multiplicities
in these \(l\) classes be \(s_1,\ldots,s_l\), allowing
zeros. Counting the unequal pairs gives
\[
            Y=s^2-\sum_{i=1}^l s_i^2
               \le s^2(1-1/l)\le n^2(1-1/l).
\]
The bound holds also for \(s=0\). Hence
\(\Pr(Y>0)\ge1/n^2\).

The event is invariant under conjugation. For a rational
prime with such Frobenius, the two fixed embeddings
supply two degree-one primes of \(K\) whose quotient
has nontrivial character value. That quotient has
absolute norm one. Apart from the primes dividing the
modulus or ramifying in \(V\), the rational prime
cannot belong to \(S\). Chebotarev proves the assertion.
\end{proof}

\begin{theorem}\label{th:uniform48}
For every \(n\ge2\) the uniform problem is decidable
under the promise
\[
                        \bar\delta(S)>1-\frac1{n^2}.
\]
\end{theorem}
\begin{proof}
Lemma~\ref{lem:disagree48} forces \(H_m(K)=H_m^{\rm all}(K)\)
for every required modulus. Use the computed groups in
Lemma~\ref{lem:ray47}. No information on a rate of
convergence of prime counts is needed.
\end{proof}

\begin{example}\label{ex:uniform48}
For three embeddings and a character of order three on
the quotient, the mean is at least \(2/3\) and the maximum
is six, giving \((2/3)/6=1/9\). For four embeddings and
order two, the largest disagreement is eight, attained
by a division into two equal pairs. The bound is then
\((1/2)/8=1/16\). We realize both bounds below.
\end{example}

\subsection{Allowing a fraction of the completely split primes}

Fix \(n=p^r\ge2\). Use the individual construction of
Section~\ref{sec:low47}, with \(M=L\) and affine group
\(G\). Write \(a_g\) for the coefficient of \(x\) in
the action of \(g\in G\) on \(\mathbb F_n\). Take the
prime \(q_0\), generator \(\gamma_0\), element \(v\)
and functional \(\ell\) used there. Apply
Lemma~\ref{lem:marker47} with \(T=\varnothing\), choosing
a single marker \(b>q_0\), \(b\ne p\), also split in
the field \(E\) of that proof. Fix a prime \(\mathfrak b\)
of \(M\) over \(b\) where \(W(v)\) is not a \(p\)-th power
in the residue field. Choose an isomorphism
\(\mathbb F_b^\times/\mathbb F_b^{\times p}\simeq\mathbb F_p\)
and denote the resulting additive residue character on
local units by \(\rho\).

\begin{lemma}\label{lem:linear48}
There is a homomorphism \(\lambda:C_b(M)\to\mathbb F_p\)
satisfying \(\lambda([(z)])=\rho(z)\) whenever \(z\)
is a unit at every prime over \(b\). The homomorphism
\[
   \mathcal L:C_b(M)\longrightarrow
                  \operatorname{Hom}_{\mathbb F_p}(\mathbb F_n,\mathbb F_p),
 \qquad
   \mathcal L(c)(w)=\sum_{g\in G}\lambda(gc)\ell(a_g w)
\]
is surjective.
\end{lemma}
\begin{proof}
On principal ideals the prescription is well defined
since every global unit is in \(U_{\varnothing,p}\)
modulo powers, hence is a local \(p\)-th power in the
residue field. It is trivial on ray principal ideals.
If \([(z)]\) is a \(p\)-th power in the ray group,
write \((z)=\mathfrak a^p(\beta)\) for \(\beta\)
totally positive and locally one modulo \(b\).
All valuations of \(z/\beta\) are multiples of \(p\).
The choice of \(b\) gives \(\rho(z)=0\). Consequently
the prescription extends by linear algebra on the
quotient of \(C_b(M)\) by \(p\)-th powers.

For a split rational prime \(q\ne b\) choose
\(\mathfrak q\) above it. If \(u\in K^\times\) has
norm one, put \(v_i=v_{\mathfrak q}(\iota_i u)\) and
\(w=\sum_i i v_i\) in \(\mathbb F_n\).
The valuation of \(W(u)\) at \(g\mathfrak q\), reduced
modulo \(p\), is
\[
     \sum_i\ell(gi)v_i=\ell(a_g w)
\]
since the translation term vanishes by \(\sum_i v_i=0\).
Thus the contribution over \(q\) to the character
of the principal ideal of \(W(u)\), when it is prime
to \(b\), is \(\mathcal L([\mathfrak q])(w)\).
Taking \(u=v\) leaves only \(q_0\), and the character
is nonzero by choice of \(\mathfrak b\). Finally
\(\mathcal L(hc)(w)=\mathcal L(c)(a_h^{-1}w)\).
The group of nonzero multipliers acts transitively on
nonzero functionals. Indeed no multiplier other than
one fixes a nonzero functional and there are \(n-1\)
such functionals. The nonzero image is therefore the
whole space.
\end{proof}

Define \(S_*\) to contain \(S_0\) and those rational
primes splitting completely in \(M\), other than \(b\),
for which \(\mathcal L([\mathfrak q])=0\) at a prime
above them. This is independent of the prime chosen,
by the transformation rule. It is a condition on
Frobenius in the narrow ray class field of \(M\) at
\(b\), Galois over \(\Q\) by invariance of the modulus,
with finitely many exceptions. In particular it has
polynomial-time membership by the polynomial gcd test
of Lemma~\ref{lem:clock47}. Conditional on complete
splitting in \(M\), the fraction retained is \(1/n\)
by Chebotarev and Lemma~\ref{lem:linear48}. Therefore
\begin{equation}\label{eq:bound48}
       \delta(S_*)=1-\frac{1-1/n}{n(n-1)}=1-\frac1{n^2}.
\end{equation}

\begin{theorem}\label{th:boundary48}
For every prime power \(n\ge2\) there is no uniform
decision algorithm under the promise
\(\delta(S)=1-1/n^2\). One fixed equation and a uniformly
polynomial-time family of membership tests suffice.
Every set used is \(S_*\) or its enlargement at primes
of a single binary length. Each ring separately admits
a decision procedure for the full class \(\mathcal N_n(S)\).
\end{theorem}
\begin{proof}
Specialize \eqref{eq:poly47} at the fixed \(b\) chosen
above. A solution over \(R_{S_*}\) gives \(u\) of norm
one congruent to \(v\) at \(b\), integral outside \(S_*\).
All valuations outside \(S_*\) vanish. At primes of
\(S_0\) the valuations of \(W(u)\) are multiples of
\(p\) by Lemma~\ref{lem:weight47}. At the other allowed
primes the contribution to \(\lambda([(W(u))])\)
is zero by the definition of \(S_*\). We obtain
\[
                0=\rho(W(u))=\rho(W(v))\ne0 .
\]
So the fixed equation has no solution there.

Let \(J\) be the set of unramified primes selected by the
Artin condition in Lemma~\ref{lem:clock47} with just the
marker \(b\) and target \(\gamma_0\bmod b\). Exclude
\(q_0,b\) and the finitely many bad primes of the test.
Each \(q\in J\) alone suffices to give a solution over
\(R_{S_*\cup\{q\}}\) by the forward proof of
Theorem~\ref{th:low47}. In particular \(J\) is disjoint
from \(S_*\). The fixed Frobenius condition has positive
density and a polynomial-time test. By the prime number
theorem and Chebotarev, every binary length \(k\ge k_0\)
has a member of \(J\), for a fixed \(k_0\). Indeed the
count below \(2^k\) minus the count below \(2^{k-1}\)
is asymptotic to a positive constant times \(2^k/k\).

On input a program \(e\), define \(S_e\) by starting
with \(S_*\). If the program halts at step \(t\), include
all members of \(J\) of length \(t+k_0\). A membership
test on a \(k\)-bit prime simulates at most \(k\) steps
and uses the two fixed Frobenius tests. A universal
machine with polynomial simulation overhead gives a
joint polynomial bound in the description length and
\(k\). The finite constant \(k_0\) can be fixed once
in the reduction. All these sets have the density in
\eqref{eq:bound48}. A uniform procedure would decide
halting, while Proposition~\ref{prop:frob48} gives a
procedure for each set separately. The latter procedure
can use the actual finite exception list, which is not
provided by the membership test.
\end{proof}

\begin{example}\label{ex:thresholds48}
For \(n=3\) we retain one third of the split primes,
giving \(5/6+1/18=8/9\). For \(n=4\) we retain one
quarter, giving \(11/12+1/48=15/16\). The gaps between
the uniform and fixed-set thresholds are thus \(1/18\)
and \(1/48\). They persist even when the membership
programs in the lower bound change only a finite set
of primes.
\end{example}

\subsection{A stronger uniform bound outside prime powers}
\label{sec:extra48}

The disagreement count in Lemma~\ref{lem:disagree48} uses
only fixed letters. To improve it we sometimes need two
cycles, possibly of different lengths. The norm-one
quotient then uses the primitive exponents from
Lemma~\ref{lem:pairs47}.

\begin{proposition}\label{prop:extra48}
Suppose \(n\ge2\) is not a prime power. Put
\[
 \epsilon_n=
 \begin{cases}
  1/27 & n=6,\\
  1/(n(n-2)) & n>6 .
 \end{cases}
\]
If \(H_m(K)\ne H_m^{\rm all}(K)\), a union of Frobenius
classes of density at least \(\epsilon_n\) is omitted by
\(S\) up to a finite set. In particular the uniform
problem is decidable when
\(\bar\delta(S)>1-\epsilon_n\). This includes equality
at \(1-1/(n(n-1))\).
\end{proposition}

\begin{proof}
Use \(\Gamma,V,H,\chi,l,u_i,Y\) from
Lemma~\ref{lem:disagree48}. Write \(L\) for the normal
closure of \(K\), \(N=\operatorname{Gal}(V/L)\) and
\(G=\Gamma/N\), the faithful permutation group on the
\(n\) embeddings. Put \(\alpha=1-1/l\). Throughout
\(n\ge6\).

Each pair orbit with nontrivial quotient character
contributes \(\alpha\) to \(\mathbb E Y\).
If there are at least two such orbits, the bound
\(Y\le n^2\alpha\) gives
\(\Pr(Y>0)\ge 2/n^2\ge\epsilon_n\). Hence suppose
there is exactly one. On \(\Gamma\setminus N\)
at most \(n-2\) letters are fixed, so there we have
\(Y\le(n-2)^2\alpha\). If \(Y\) vanishes on \(N\)
this already suffices.

\paragraph{The labels.}
For each letter \(i\) let \(\lambda_i=u_i|_N\).
Choose a reference letter \(i_0\) and write
\[
 x_i=\lambda_i/\lambda_{i_0}\in
       \operatorname{Hom}(N,\mu_l).
\]
We write this last group additively as a vector space
over \(\mathbb F_l\), so a difference of labels denotes
a ratio of characters. There are \(q\ge2\) different
labels, since \(Y\) does not vanish identically on \(N\).
Equality of labels is invariant under \(G\). Indeed for
a lift \(\tau\in\Gamma\) of \(g\in G\) and \(z\in N\),
\[
          \lambda_{gi}(z)=\lambda_i(\tau^{-1}z\tau)
\]
by the definition using cosets. The letters of a given
label form a block of common size \(d=n/q\).
Every ordered pair from distinct blocks has a nontrivial
quotient character already on \(N\). These pairs thus
form exactly the one contributing orbit. All other
quotient characters are trivial on their respective
pair stabilizers.

Let \(t\) be the order in \(G\) of the stabilizer of
an ordered pair from distinct blocks. Then
\[
           |G|=t n(n-d),\qquad
           \mathbb E(Y\boldsymbol 1_N)=\alpha/t .
\]
For the second identity condition on membership in
\(N\), where each of the \(n(n-d)\) pairs disagrees
with probability \(\alpha\). If \(t\ge2\), bounding
\(Y\) separately on \(N\) and its complement gives
\[
 \Pr(Y>0)
 \ \ge\ \frac{1/t}{n^2}+\frac{1-1/t}{(n-2)^2}
 \ \ge\ \frac12\left(\frac1{n^2}+\frac1{(n-2)^2}\right)
 \ \ge\ \frac1{n(n-2)} .
\]
We henceforth have \(t=1\). Now \(Y>0\) occurs only
in \(N\), since any element fixing a pair from distinct
blocks projects to the identity. It has probability at
least \(1/n^2\) by Lemma~\ref{lem:disagree48}.

\paragraph{Two cycles.}
Let \(g\ne1\) in \(G\) have two different cycles
\(A,B\) of lengths \(f_A,f_B\). Put
\(h=\operatorname{lcm}(f_A,f_B)\). Suppose that
\begin{equation}\label{eq:cycles48}
   \frac h{f_A}\sum_{i\in A} x_i
              \ne \frac h{f_B}\sum_{j\in B} x_j .
\end{equation}
The multipliers are integers before reduction modulo \(l\).
We claim that at least a fraction \(\alpha\) of the
coset above \(g\) gives an additional obstruction.

For a lift \(\sigma\) of \(g\) take \(i\in A,\ j\in B\).
At a prime with arithmetic Frobenius \(\sigma\), the
value of \(\chi\) on the corresponding norm-one
quotient of prime ideals is
\[
   R(\sigma)=
    u_i(\sigma^{f_A})^{h/f_A}
    u_j(\sigma^{f_B})^{-h/f_B}.
\]
Indeed the Frobenius on each prime of \(K\) uses its
residue degree, and the two ideal powers have equal
absolute norm. This uses the same calculation as in
Proposition~\ref{prop:frob48}, away from the finitely
many ramified primes and primes of the modulus.
For \(z\in N\), expansion of \((\sigma z)^{f_A}\) gives
\[
 \frac{u_i((\sigma z)^{f_A})}{u_i(\sigma^{f_A})}
   =\prod_{a=0}^{f_A-1}\lambda_i(\sigma^{-a}z\sigma^a)
   =\prod_{i'\in A}\lambda_{i'}(z).
\]
The analogous formula for \(B\) shows that
\(R(\sigma z)/R(\sigma)\) is the character represented
by the difference in~\eqref{eq:cycles48}. The reference
character cancels, since each side uses \(h\) factors.
By hypothesis this character is nontrivial of order
\(l\). Thus at most \(1/l\) of the lifts have
\(R(\sigma z)=1\). All other lifts, and all their
conjugates, exclude the underlying prime from \(S\).
Indeed a prime in \(S\) would give a quotient in \(H_m(K)\)
on which \(\chi\) is trivial. The conjugacy classes
so obtained are disjoint from \(N\).
Chebotarev and the fixed-letter count now give omitted
density at least
\[
          \frac1{n^2}+\frac{\alpha}{|G|}
          \ \ge\ \frac1{n^2}+\frac1{2n(n-1)}
          \ \ge\ \frac1{n(n-2)}
\]
since \(n\ge6\). It remains to treat the case where
no such two cycles exist.

\paragraph{The size of a block.}
Suppose first that \(d\) has a prime factor \(r\ne l\).
The stabilizer of two specified distinct blocks in
order has size
\[
            \frac{|G|}{q(q-1)}=d^2
\]
by transitivity on ordered pairs from distinct blocks.
Take an element of order \(r\) in this stabilizer.
A cycle in the first block and a cycle in the second
have lengths one or \(r\). If the labels are \(x,y\),
the two sides of~\eqref{eq:cycles48} are \(h x,h y\).
They are distinct since \(l\nmid h\), a contradiction.
Thus \(d\) is a power of \(l\), allowing \(d=1\).

\paragraph{Exchanging two letters.}
Let \(\mathcal A\) be the set of labels. For distinct
\(x,y\in\mathcal A\) choose a letter of each. An
element \(g\in G\) exchanges these two letters, by
transitivity on the ordered pairs. Its square fixes
the pair, hence \(g\) is an involution because \(t=1\).
Compare that two-cycle with each other cycle of \(g\).
By failure of~\eqref{eq:cycles48}, on a fixed letter
of label \(z\) we have \(2z=x+y\), and on a two-cycle
the labels sum to \(x+y\). Thus the permutation
\(z\mapsto x+y-z\) preserves \(\mathcal A\).

If \(q\ge3\), given distinct \(y,z\) take \(x\) different
from both. Composing the two permutations for \(x,y\)
and \(x,z\) shows that translation by \(y-z\) preserves
\(\mathcal A\). Since \(\mathcal A\) contains zero,
it is an additive subgroup. Then \(q\), hence \(n=dq\),
is a power of \(l\), contrary to hypothesis.
If \(q=2\) and \(l=2\) the same contradiction is immediate.

Finally suppose \(q=2\) and \(l\) is odd. On \(N\)
disagreement occurs exactly when the ratio of the
two distinct characters is nontrivial at the given
element. Since \(|G|=n^2/2\), this gives
\[
                 \Pr(Y>0)=\frac{2\alpha}{n^2}
                               \ge\frac4{3n^2}.
\]
This is \(1/27\) as a lower bound at \(n=6\), and
it is at least \(1/(n(n-2))\) for \(n\ge8\).
The only integer between six and eight is prime.
This proves the claimed density bound in every case.

As in Theorem~\ref{th:uniform48}, the promised upper
density forces equality of the two ray subgroups at
every required modulus. Lemma~\ref{lem:ray47} gives
the uniform decision procedure. Finally
\(\epsilon_n>1/(n(n-1))\), including at \(n=6\).
\end{proof}

For degree six, for example, an upper density strictly
greater than \(26/27\) suffices in place of \(35/36\).
We do not claim optimality outside prime powers.

\subsection{Two blocks and the exact answer in degree six}

\begin{theorem}\label{th:six48}
Let \(m=p^r\) with \(p\) an odd prime and \(r\ge1\).
In degree \(n=2m\) there is a fixed computable \(S\)
of density \(1-1/(2m^2)\) for which \(\mathcal N_n(S)\)
is undecidable. For the uniform problem one fixed equation
suffices for undecidability at density
\[
                       1-\frac{1-1/p}{2m^2}.
\]
The membership tests in both constructions take polynomial
time. In particular the uniform threshold in degree six
is exactly \(26/27\).
\end{theorem}

\begin{proof}
Use \(G=(C_m\times C_m)\rtimes C_2\) of order \(2m^2\)
on two blocks of \(m\) letters. The cyclic groups translate
the blocks independently and the involution interchanges
them. The action is transitive and faithful. The group is
solvable, so as in Section~\ref{sec:low47} we can take a
Galois realization \(M/\Q\) and the fixed field \(K\)
of one letter stabilizer. Number the blocks zero and one,
with the distinguished letter in block zero. Put
\[
             W(u)=\prod_{i\text{ in block one}}\iota_i(u).
\]
Write \(\varepsilon(g)=1\) for an element preserving
the blocks separately and \(-1\) for an interchange.

Let \(u\) have norm one. Its two block sums of embedding
valuations at any prime of \(M\) add to zero.
For a nonidentity unramified Frobenius translating the
blocks, at least one translation is nontrivial. Its cycles
all have length divisible by \(p\), so the sum on that
block is divisible by \(p\), and so is the other sum.
For a Frobenius interchanging the blocks, every cycle
meets them equally often, hence both sums vanish.
This proves the conclusion of Lemma~\ref{lem:weight47}
on the set \(S_0\) of primes with nonidentity Frobenius,
of density \(1-1/(2m^2)\).

Choose \(q_0,\gamma_0\) as before and take \(\sigma\)
interchanging the blocks. The valuation vector for
\(v=N_{M/K}(\gamma_0/\sigma\gamma_0)\) at \(\mathfrak q_0\)
has entries \(1,-1\) at letters in opposite blocks,
so \(v_{\mathfrak q_0}(W(v))=-1\).
These are the two valuation facts required by
Lemmas~\ref{lem:marker47} and~\ref{lem:clock47}
and the two implications for~\eqref{eq:poly47}.
The marker proof uses the latter valuation to obtain
ramification at \(q_0\), and the negative implication
uses divisibility at the nonsplit primes before cancelling
later additions. This proves the fixed-set assertion.
The positive points are again Zariski dense. The
translates of the difference vector compare every pair
from opposite blocks, and the resulting complete
bipartite graph is connected. Thus a character taking
a root of unity value must again have all exponents equal.

For the uniform assertion take a single marker \(b\)
as in Section~\ref{sec:uniform48}. Define \(\lambda\)
as in Lemma~\ref{lem:linear48}, whose extension argument
uses only the marker property. This time put
\[
            \mathcal L(c)=\sum_{g\in G}\varepsilon(g)\lambda(gc)
                            \quad\text{in }\mathbb F_p .
\]
At a split prime the valuation of \(W(u)\) at
\(g\mathfrak q\) is \(\varepsilon(g)\) times its valuation
at \(\mathfrak q\), since the two block sums add to zero.
Consequently the contribution to the character of the
principal ideal of \(W(u)\) is
\(v_{\mathfrak q}(W(u))\mathcal L([\mathfrak q])\).
At \(u=v\) the contribution at \(q_0\) is nonzero by
the marker, so \(\mathcal L\) is onto. Its kernel is
\(G\)-invariant since
\(\mathcal L(hc)=\varepsilon(h)\mathcal L(c)\).

Add to \(S_0\) the completely split primes other than \(b\)
whose classes lie in this kernel. This adds a fraction
\(1/p\) of the completely split primes, giving the
displayed density. No solution of~\eqref{eq:poly47} at
\(b\) can exist, since the character contribution of
every allowed prime is zero. The positive-density set
of individual primes permitting a solution and the
halting reduction using one binary length now follow
as in Theorem~\ref{th:boundary48}. As there, each ring
in this uniform construction separately admits a decision
procedure. For \(m=3\) the omitted fraction is
\((2/3)/18=1/27\), matching Proposition~\ref{prop:extra48}.
\end{proof}

\begin{example}\label{ex:six48}
A field for the last assertion is generated by a root of
\(T^6-4T^3+7\). In \(F=\Q(\sqrt{-3})\) put
\(a=2+\sqrt{-3}\). The elements \(a,\bar a\) generate
the two distinct primes over seven, as their norm is
seven and their difference is prime to seven. The first
cube root has degree three by Eisenstein at \((a)\).
The second prime is unramified in this extension by
the discriminant of \(T^3-a\). Thus \(T^3-\bar a\)
is still Eisenstein there. Since \(F\) contains the cube
roots of unity, the two radicals give a Galois extension
of \(F\) of group \(C_3^2\). Complex conjugation
interchanges their two triples. A single radical already
generates \(F\) inside its degree-six field over \(\Q\),
so this is exactly the required permutation action on
the roots. The two densities constructed here are
\(17/18\) and \(26/27\). We have proved sharpness of the
second one.
\end{example}

\subsection{The fixed-set threshold in degree six}

\begin{theorem}\label{th:fixedsix48}
The maximum upper density of a computable \(S\) for which
\(\mathcal N_6(S)\) is undecidable is \(17/18\).
\end{theorem}
\begin{proof}
The lower bound follows from Theorem~\ref{th:six48}.
Suppose \(\epsilon=1-\bar\delta(S)<1/18\). We must
handle varying fields and then a finite list of fixed
fields. We use the full group on three blocks of two
letters in the first step, and a subgroup of index two
in the second.

\paragraph{Pair orbits.}
A pair orbit has size \(d\) equal to six times a
suborbit length among the other five letters. For
\(d=24\) the stabilizer of each letter fixes exactly
one other letter. These two letters have equal
stabilizers by transitivity, so the pairing partitions
the letters into three blocks. The orbit consists of
all pairs from different blocks. The group \(G\)
is contained in \(C_2^3\rtimes S_3\) and projects onto
\(S_3\), since the block action is doubly transitive.
Its order is 24 or 48. In order 24 the kernel of the
projection consists of the even flips. Indeed this
is the only invariant plane in \(\mathbb F_2^3\),
since its defining linear form must be invariant under
coordinate permutations.

\paragraph{Finiteness of the exceptional list.}
Suppose there are infinitely many exceptional fields in
the sense of Section~\ref{sec:joint48}. Choose the
subsequence of Lemma~\ref{lem:mean48} with the same
pair action, writing \(N_i=\operatorname{Gal}(L_i/B)\).
The omitted mass for each chosen pair field is at least
\(1/2\) by~\eqref{eq:miss47}. Thus the orbit bound
\(c\) must exceed nine. Every orbit of \(N_i\) has
at least two members, so \(d>18\). If \(d=30\) the
action on letters is doubly transitive, hence primitive,
and \(N_i\) is transitive on letters. Thus \(c\le5\).
For \(d=24\) the \(N_i\)-orbits on pairs have equal
size by normality, so they must have size two.
The orbits on letters then also have size two and
must be the indicated blocks, by uniqueness of the
other letter fixed by a point stabilizer. On any
two blocks the subgroup has order two in its action
there, and is transitive on both, hence flips both
together. Thus \(N_i\) consists of the identity and
the simultaneous flip on all three blocks. This
requires \(|G|=48\).

In this last action let \(X_i'\) count fixed ordered
pairs from different blocks only when the Frobenius
flips exactly one block and does nothing else, and be
zero otherwise. Its nonzero value is eight. Its mean
is \(3\cdot8/48=1/2\). We claim that the omitted mass
for this count is at least \(1/4\). Over the pair field
\(P_i\) the closure \(L_i\) is quadratic, generated
in the Galois correspondence by the flip of the third
block. For a degree-one prime of \(P_i\), being inert
there is exactly the condition counted by \(X_i'\).
Take the nontrivial abelian ray extension of \(P_i\)
cut out by the proper group \(D_m(P_i)\). Conditional
on nonidentity in the quadratic extension, the
probability of nonidentity in this ray extension is
at least half. Indeed either the quadratic extension
is contained in it or the two are disjoint. Chebotarev
over \(P_i\) proves the claim, since nonidentity in
the ray extension forces omission from \(S\), apart
from finitely many primes.

On a coset of \(N_i\) at most one of the two elements
is a single flip, so the conditional mean of \(X_i'\)
is at most four. The proof of Lemma~\ref{lem:mean48}
applies to these bounded class functions with this
conditional mean, giving \(1/4\le4\epsilon\).
This contradicts \(\epsilon<1/18\).

\paragraph{A fixed field.}
For \(d\le18\) a random group element fixes a pair in
the given orbit with probability at least \(1/d\),
by the mean fixed point count. For \(d=24\) and
\(|G|=48\) the single flips alone give probability
\(1/16\). For \(d=30\) the order of \(G\) is at
least 60. In fact order 30 would give a sharply
doubly transitive group. The six point stabilizers
would contribute 24 distinct nonidentity elements of
order five, leaving only five elements for all other
orders. A Sylow three-subgroup would then be unique
by the Sylow congruence, impossible by primitivity.
Since nonidentity elements fix at most twelve ordered
pairs, the required probability in this case is at least
\[
      \frac1{|G|}+\frac{1-30/|G|}{12}
             \ge \frac1{12}-\frac{3}{120}>\frac1{18}.
\]
In all these cases Lemma~\ref{lem:positive48} applies.

\paragraph{The regular orbit of length 24.}
Here \(|G|=24\) and \(P=L\) for the orbit across
blocks. We bound the index of \(H_m(K)\) in
\(H_m^{\rm all}(K)\) independently of the allowed
modulus \(m\). Use \(\Gamma,V,H,g_i\) as in
Lemma~\ref{lem:disagree48} and \(N=\operatorname{Gal}(V/L)\).
In place of a character take the additive map
\[
  x_i:N\longrightarrow C_m(K)/H_m(K),\qquad
  z\longmapsto [\,g_i^{-1}z g_i\,],
\]
where brackets mean restriction to the ray field over
\(K\), inverse arithmetic reciprocity and projection.

Let \(g\in G\) have conjugacy class of size at least two.
Its primes in \(S\) have upper density at least
\(2/24-\epsilon>0\). For two cycles \(A,B\) of lengths
\(f_A,f_B\) and \(h=\operatorname{lcm}(f_A,f_B)\),
the image of
\[
             \frac h{f_A}\sum_{i\in A}x_i
                     -\frac h{f_B}\sum_{j\in B}x_j
\]
has bounded order independently of \(m\). Indeed on
the lifts of \(g\) the class of the corresponding
norm-one quotient is a constant plus this map on \(N\),
by the product calculation in Proposition~\ref{prop:extra48}.
If the image has order \(b\), at most a fraction \(1/b\)
of the lifts can give zero. An unramified prime of
\(S\) requires zero for every such quotient. The latter
condition is invariant under conjugation, so Chebotarev
bounds the upper density of these primes by
\(|{\rm Cl}(g)|/(24b)\), as required.

Call a map bounded if its image has bounded order as
\(m\) varies. Finite sums and differences of bounded
maps are bounded. A double flip fixing one block has
class size three. Comparing the two fixed letters
gives a bounded difference within each block. Write
\(x,y,z\) for maps of one letter per block, up to
bounded differences. Comparing a flipped pair with a
fixed letter gives \(2x-2z\) bounded, and likewise for
any two blocks.

An element exchanging any two specified letters in
different blocks exists. Its square fixes the ordered
pair, so it is an involution. Its projection to
\(S_3\) is a transposition, hence its class has
size at least three. Compare the exchanged pair
with a cycle in the third block, of length one or
two. This gives \(x+y-2z\) bounded in either case,
using the bounded difference on the third block.
Subtracting \(2y-2z\) proves that \(x-y\) is bounded.

For a cross-block pair the image of \(\Delta_{ij}(C_m(L))\)
modulo \(H_m(K)\) is exactly the image of \(x_i-x_j\),
by reciprocity, or by checking prime ideals of \(L\)
and using Chebotarev over \(L\). For the within-block
pair the corresponding image has bounded order by
Lemma~\ref{lem:positive48} and its index argument.
The ramified contribution already belongs to \(H_m(K)\).
Thus the asserted index is bounded. When one modulus
divides another both groups project onto their counterparts
for the smaller modulus. For \(H_m(K)\) the generating
primes are unchanged, and for \(H_m^{\rm all}(K)\)
use the full pair ray groups. A maximizing modulus and
its subgroup now compute \(H_m(K)\) at every modulus by
the argument of Lemma~\ref{lem:index47}, inside
\(H_m^{\rm all}(K)\).

This gives finite tables for each field on the finite
exceptional list. For all other fields use the full
pair groups. Lemma~\ref{lem:ray47} finishes the proof.
\end{proof}

\subsection{A common answer in degrees three and four}

For two uniform questions to encode the same undecidable
set, both equations must give the same answer at each input.
This suggests the following promise problem. Given one
membership program for \(S\), a cubic instance of
Definition~\ref{def:norm47} and a quartic instance, suppose
that either both are soluble or neither is soluble. Determine
their common answer. The fields and parameters may vary
independently.

\begin{theorem}\label{th:promise48}
The common-answer problem in degrees three and four is
decidable when \(\bar\delta(S)>121/144\). At
\(\delta(S)=121/144\) it is undecidable, even for two
fixed equations and uniformly polynomial-time membership
programs. The sets used for this lower bound differ
from a fixed set only at primes of at most one binary
length per input.
\end{theorem}

\begin{proof}
Suppose first that for each field there is an allowed
modulus at which \(H_m(K)\) is proper in
\(H_m^{\rm all}(K)\). The moduli may differ. Apply
Lemma~\ref{lem:disagree48} for the two fields on one
finite Galois extension containing both normal ray
closures. All characters are pulled back to this
extension. Write \(E,L\) for the normal closures of
the cubic and quartic fields, respectively, and
\(A,B\) for the two events \(Y>0\), with \(A\)
the cubic event. We show
\begin{equation}\label{eq:promise48}
                   \Pr(A\cup B)\ge23/144.
\end{equation}
As before these events exclude primes of \(S\) up to
finitely many exceptions. In the probability computations
write \({\rm Spl}(D)\) for the subgroup acting trivially
on \(D\).

If the cubic group is cyclic, the two pair orbits are
reverses of one another. Both contribute to the mean,
giving \(\Pr(A)\ge2/9\), enough by itself. Thus take
the cubic group to be \(S_3\). A fixed pair requires
the identity on \(E\). On this subgroup the three
characters, divided by the first one, are all distinct
by double transitivity and nontriviality on a pair.
The vector of ratios has image of order \(a\ge3\),
since a finite abelian group of smaller order cannot
support three distinct characters. Consequently
\[
        A\subseteq{\rm Spl}(E),\qquad
        \Pr(A)=(1-1/a)/6 .
\]
This is \(1/9\) for \(a=3\) and at least \(1/8\)
otherwise.

\paragraph{Quartic groups with transpositions.}
If a contributing pair has a stabilizer of order two
in the quartic permutation group, consider the
nonidentity element of that stabilizer. It is a
transposition. Conditional on this permutation,
the corresponding quotient character differs
from one with probability at least \(1/2\). Indeed
on the kernel over \(L\) the character is nontrivial,
giving a uniform coset of values of prime order,
or it factors through the stabilizer and takes value
\(-1\) on the entire transposition coset.
The transpositions in question form a class of
size six in \(S_4\) or two in the order-eight group.
In the latter case they are the individual flips
of the two blocks. In both groups the class has
probability \(1/4\).

If \(E\cap L=\Q\), conditioning on the permutation
gives probability \(1/6\) of fixing \(E\), so
\(\Pr(B\setminus{\rm Spl}(E))\ge(1/4)(1/2-1/6)=1/12\).
When the intersection is nontrivial, a transposition
in \(S_4\) acts nontrivially on that intersection,
since the transpositions generate \(S_4\). In the
order-eight group the intersection can be quadratic
and a single flip might fix it. In that case the
conditional probability of fixing \(E\) is at most
\(1/3\). If the flip fixes the intersection, the
additional condition over \(L\) comes from a cyclic
group of order three. A character nontrivial on
the kernel over \(L\) either has order at least three
there, giving at least \(2/3-1/3=1/3\) outside
\({\rm Spl}(E)\), or has order two there and is
independent of the order-three condition. In the
latter case the fraction is \((1/2)(2/3)=1/3\).
If the character is constant nontrivial on this coset,
at least \(2/3\) remains. This proves the bound
\(1/12\) in all these cases.

\paragraph{The other quartic cases.}
Every contributing pair now has trivial stabilizer in
the quartic group \(G\). Thus \(B\) is supported on
\({\rm Spl}(L)\), where it is the complement of the
kernel of a vector of characters. Put \(r=[E:E\cap L]\).
Conditioning on \({\rm Spl}(E)\) within this subgroup
can only decrease the probability of a nonzero vector,
since it restricts the vector to a subgroup. Hence
\[
      \Pr(B\setminus{\rm Spl}(E))\ge(1-1/r)\Pr(B).
\]
For \(|G|=4\) this gives at least
\((2/3)(1/8)=1/12\). For \(A_4\) we have \(r=6\)
and \(\Pr(B)\ge1/16\) by Lemma~\ref{lem:disagree48},
giving at least \(5/96>7/144\). These bounds suffice
since \(\Pr(A)\ge1/9\).

Only the order-eight group remains. It is the full
group on two blocks of size two. Within either block
the two letters have equal characters on the kernel
over \(L\), since their pair stabilizer has order two
and that orbit does not contribute. Across the two
blocks the ratio has prime order \(l\). We obtain
\(\Pr(B)=(1-1/l)/8\). For \(l\ge3\) the part outside
\({\rm Spl}(E)\) has probability at least \(1/18\).
For \(l=2\) and \(r=6\) it has probability at least
\(5/96\). For \(l=2,r=3\) it has probability at least
\(1/24\), enough if \(a\ge4\).

In the last case \(a=3,l=2,r=3\), the compositum
\(EL\) has degree 24. The cubic ratio vector still
has image of order three over \(EL\), since
\([EL:E]=4\). The quartic ratio still has order two
there, since \([EL:L]=3\). The two images are
independent by coprimality. Thus
\[
   \Pr(A\cap B)=\frac1{24}\frac23\frac12=\frac1{72},
   \qquad
   \Pr(A\cup B)=\frac19+\frac1{16}-\frac1{72}
                         =\frac{23}{144}.
\]
This proves~\eqref{eq:promise48}.

Above the stated threshold at least one field therefore
has the full subgroup at every required modulus. Run
the ray decision in both fields with \(H_m^{\rm all}(K)\)
in place of \(H_m(K)\). A genuine solution passes the
relaxed test, and for at least one of the two fields
the test is exact. Under the promise the common answer
is affirmative exactly when both relaxed tests pass.
The algorithm need not identify the exact test.

\paragraph{Attainment.}
Take \(E\) to be the splitting field of \(T^3-2\).
Over \(F=\Q(\sqrt{-3})\) put \(a_0=2+\sqrt{-3}\) and
\[
       L=F(\sqrt{a_0},\sqrt{\bar a_0}).
\]
The valuations at the two primes over seven give
independent square classes, as in Example~\ref{ex:six48}.
Thus \(L\) is the splitting field of \(T^4-4T^2+7\)
with group of order eight acting on two blocks.
A root generates a quartic field since its square
generates \(F\). We have \(E\cap L=F\) by the degrees.

Use the uniform construction of Theorem~\ref{th:boundary48}
for the cubic and the two-block construction of
Theorem~\ref{th:six48} for the quartic with \(m=p=2\).
The latter construction works unchanged for \(p=2\):
the translation lengths in a moved block are even,
the block sum for an interchange is zero over \(\Z\),
and the initial valuation \(-1\) is odd. The sign
in \(\mathcal L\) now reduces to one. In particular
the nonzero value at \(q_0\) still proves surjectivity.
Choose distinct markers and take the intersection of
the two base sets, removing both markers. The omitted
parts within the two splitting sets are detected by
surjective characters of orders three and two respectively.
Their intersection has density \(1/72\) by the same
coprimality calculation over \(EL\), using the compositum
of the two ray fields. Hence this base has density
\(121/144\). Neither equation has a solution on it.

For each equation take the positive-density set of primes
which give a solution individually by the prescribed
generator construction in Theorem~\ref{th:boundary48}.
These particular solutions use only that one prime in
denominators, so they work also over the smaller base
with that prime adjoined. Remove both markers and all
fixed exceptional primes from both lists. Choose the minimum binary length above those of
all the exceptions and large enough that every length
from then on meets both lists. At a halting step
add the primes of the corresponding length in their
union. The resulting membership programs have the same
polynomial time bound as before, both equations always
give the same answer, and either answer decides halting.
\end{proof}

\begin{example}\label{ex:common48}
Taking independent splitting fields in the uniform
construction would give \((8/9)(15/16)=5/6\) when
the omitted conditions are independent. Sharing
\(F\) raises this to \(121/144\), a gain of \(1/144\).
This use of a quadratic intersection differs from
the forced disjointness for the fixed ring in
Theorem~\ref{th:both48}.
\end{example}

\section{The contrast with quadratic equations}
\label{sec:quadratics47}

\begin{corollary}\label{cor:quad47}
Over the rational localization in Corollary~\ref{cor:joint47},
the least total degree at which a single polynomial
equation can have undecidable solubility is three.
The same is true for the cubic example of density \(5/6\).
At the quartic endpoint \(11/12\) all quadratic equations
and all members of \(\mathcal N_3(S)\) are decidable.
\end{corollary}

\begin{proof}
The cubic and quartic assertions follow from
Theorems~\ref{th:low47} and~\ref{th:high47} and
Corollary~\ref{cor:joint47}. We give the quadratic
argument to clarify why an arbitrary number of variables
is allowed. It suffices that \(\bar\delta(S)>1/2\).

Use a unimodular change of variables to separate the
radical of the quadratic part, whose integer lattice
is saturated. If the radical has a nonzero linear term,
solve a finite congruence on the remaining variables
modulo the gcd of the linear coefficients there.
Indeed \(R_S/dR_S\) is the residue ring for the part
of \(d\) supported outside \(S\). Otherwise discard the
radical. Constant and univariate equations are immediate.
In rank two a nonsplit form becomes a scalar times a
quadratic norm under a rational change of basis, by
diagonalization. Apply Theorem~\ref{th:high47} after
completing the square.

For a split binary form clear denominators to obtain
\(UV=c\) in an integral affine lattice over \(R_S\).
As in Lemma~\ref{lem:ray47} only residues modulo some
\(m\) supported outside \(S\) are needed in addition
to integrality over \(R_S\). For \(c=0\) use the two
lines. Otherwise distribute the exponents of \(|c|\)
outside \(S\) between the two factors in all possible
ways, putting the remaining signed factor in \(V\).
All pairs for one distribution are \((U_0 z,V_0/z)\)
with \(z\in R_S^\times\). The residues of these units
fill \((\Z/m\Z)^\times\), since a proper subgroup
contains at most half the primes in relative density,
whereas all primes of \(S\) are units in \(R_S\).
Try every unit residue.

For rank at least three, completion of squares gives
a nondegenerate integral form \(Q\), an integer \(c\)
and the conditions
\[
        Q(y)=c,\qquad y\in a+mR_S^r
          \quad (a\in\Z^r,\ m\text{ supported outside }S).
\]
For \(c=0\) first test zero. For nonzero points decide
rational isotropy by Hasse--Minkowski and check the
local cosets at primes dividing \(m\). A coset containing
zero admits a scaled nonzero isotropic point. Weak
approximation on the smooth cone follows from the dense
rational chart given by a hyperbolic plane, writing
\(uv=Q'(w)\) with \(u\ne0\). Clear the remaining
denominators by multiplying by an integer congruent
to one modulo \(m\), possible by the Chinese remainder
theorem.

For \(c\ne0\) decide rational representation first by
Hasse--Minkowski applied to \(Q\perp\langle-c\rangle\).
A rational isotropic form represents every scalar,
so an isotropic vector with last coordinate zero also
suffices. Find a rational solution \(e\) by enumeration.
Outside \(S\) check the cosets locally at primes dividing
\(m\) and denominators of \(e\). Elsewhere outside \(S\)
use \(e\). All required local tests at smooth points
terminate by finite precision search. Failure is detected
by compactness, and at a solution a partial derivative
is nonzero, giving a one-variable Hensel certificate
at sufficiently high precision.

For sufficiency use the approximation theorems of
Colliot-Th\'el\`ene and Xu~\cite[Theorems 6.1 and 6.3]{CTX}
for representation of a unary form. Choose an odd good
prime \(p_0\in S\) where \(Q\) is unimodular, hence
isotropic by reduction and lifting. At primes of \(S\)
and at infinity start with \(e\). In rank at least four
there is no further obstruction. In rank three the sum
of local spinor norm classes for the quadratic algebra
of discriminant class \(-\det(Q)c\) must vanish in
\(\Z/2\Z\). The sum is zero for a split algebra.
Otherwise choose a second good prime of \(S\) inert in
this quadratic field, possible by the density hypothesis.
At this place the local spinor norm is surjective since
the isotropic form contains a hyperbolic plane. Products
of two reflections there realize every square class.
Thus one may change the local vector by a rotation to
correct either value of the sum.

Multiply all local vectors and the rational reference
point by a common positive integer \(d\) supported on
\(S\) clearing the finitely many local denominators
there. This replaces \(c\) by \(d^2c\) and preserves
the comparison rotations and their spinor classes.
The cited theorems now give a point integral away
from \(p_0\) approximating the chosen integral vectors
at primes dividing \(m\). Divide by \(d\). This proves
sufficiency and completes the decision procedure.
\end{proof}

For instance \(55/72-3/4=1/72\). On this same ring even
a single ternary cubic family is complete although adding
any number of variables to a single quadratic keeps its
solubility decidable. The assertion concerns total degree
in the unknowns, with the parameter specialized.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.

\begingroup\small
\begin{thebibliography}{99}
\bibitem{AKS} M. Agrawal, N. Kayal and N. Saxena.
\href{https://doi.org/10.4007/annals.2004.160.781}{PRIMES is in P}.
\emph{Ann. of Math.} (2) \textbf{160} (2004), 781--793.
\bibitem{CohenStevenhagen} H. Cohen and P. Stevenhagen.
\href{https://arxiv.org/abs/0802.3843}{Computational class field theory}.
arXiv:0802.3843, 2008.
\bibitem{CTX} J.-L. Colliot-Th\'el\`ene and F. Xu.
\href{https://doi.org/10.1112/S0010437X0800376X}{Brauer--Manin obstruction
for integral points of homogeneous spaces and representation by integral
quadratic forms}. \emph{Compos. Math.} \textbf{145} (2009), 309--363.
See Theorems 6.1 and 6.3.
\bibitem{RM19} R. Miller.
\href{https://arxiv.org/abs/1907.03147}{HTP-complete rings of rational numbers}.
arXiv:1907.03147v2, 2021.
\bibitem{MilneCFT} J. S. Milne.
\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{Class Field Theory}.
Version 4.03, 2020, Chapter V.
\bibitem{Poonen03} B. Poonen.
\href{https://arxiv.org/abs/math/0306277}{Hilbert's Tenth Problem and
Mazur's conjecture for large subrings of \(\Q\)}.
\emph{J. Amer. Math. Soc.} \textbf{16} (2003), 981--990.
\bibitem{SW47} A. Schmidt and K. Wingberg.
\href{https://arxiv.org/abs/math/9809211}{Safarevic's theorem on solvable groups as Galois groups}.
arXiv:math/9809211, 1998.
\bibitem{SX} Z.-W. Sun and J. Xie.
\href{https://hexagonmath.org/pdf/2612.00568v1}{On Hilbert's tenth problem with 4 or 5 unknowns}.
Hexagon preprint 2612.00568v1, 6 December 2026.
\bibitem{TZ} J. Thorner and A. Zaman.
\href{https://arxiv.org/abs/1803.02823}{A unified and improved Chebotarev density theorem}.
\emph{Algebra Number Theory} \textbf{13} (2019), 1039--1068.
\end{thebibliography}
\endgroup
\end{document}